\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,booktabs,needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage{microtype}
\DeclareMicrotypeSet[expansion]{prose}{encoding=T1,family=rm*}
\UseMicrotypeSet[expansion]{prose}
\usepackage[letterpaper,textwidth=6.2in,textheight=9in,centering]{geometry}
\usepackage[hidelinks,pdfencoding=auto]{hyperref}
\hypersetup{pdftitle={Relative Pivotal Heights and Local-to-Global Obstructions in Fusion Categories},
  pdfauthor={Ce Shen},pdfkeywords={fusion category, module trace,
  pivotal height, Morita equivalence},
  pdfsubject={Matching heights, Morita contexts and planar pivotality}}
\usepackage{bookmark}

\newtheorem{major}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\numberwithin{equation}{section}

\newcommand{\C}{\mathcal C}
\newcommand{\D}{\mathcal D}
\newcommand{\T}{\mathcal T}
\newcommand{\R}{\mathcal R}
\newcommand{\E}{\mathcal E}
\newcommand{\F}{\mathcal F}
\newcommand{\PP}{\mathcal P}

\newcommand{\CC}{\mathbb C}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\one}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\id}{\mathrm{id}}
\newcommand{\ab}{\mathrm{ab}}

\newcommand{\rev}{\mathrm{rev}}
\newcommand{\vct}{\mathrm{Vec}}
\newcommand{\univ}{\mathrm{U}}
\newcommand{\cyc}[1]{\ZZ/#1\ZZ}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\FP}{FPdim}
\DeclareMathOperator{\Aut}{Aut}

\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Irr}{Irr}
\DeclareMathOperator{\Piv}{Piv}

\DeclareMathOperator{\htwo}{ht_2}

\makeatletter
\renewcommand{\@setauthors}{%
  \begin{center}
    {\small\scshape\authors\par}
    \vspace{4pt}
    \footnotesize
    \def\address##1##2{##2\par}
    \def\email##1##2{\href{mailto:##2}{\texttt{##2}}\par}
    \addresses
  \end{center}
  \global\let\addresses\@empty
}
\makeatother

\newcommand{\A}{\mathcal A}
\newcommand{\B}{\mathcal B}
\newcommand{\M}{\mathcal M}

\newcommand{\X}{\mathcal X}
\newcommand{\K}{\mathcal K}

\newcommand{\mop}{\mathrm{mop}}
\newcommand{\bo}{\boxtimes}
\newcommand{\FF}{\mathbb F_2}
\newcommand{\hx}[1]{\href{https://hexagonmath.org/#1}{hexagon:#1}}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Fun}{Fun}
\DeclareMathOperator{\Rep}{Rep}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\ptr}{ptr}
\DeclareMathOperator{\rad}{rad}

\title[Relative Pivotal Heights and Local-to-Global Obstructions]{Relative Pivotal Heights and Local-to-Global\\
Obstructions in Fusion Categories}
\author{Ce Shen}
\address{Beijing Institute of Mathematical Sciences and Applications (BIMSA)\\
  Huairou District, Beijing 101408, China}
\email{shence@bimsa.cn}
\date{December 17, 2026}

\begin{document}

\begin{abstract}
We study common matched pivots for module categories over a complex
fusion category. The least slope order of such a pivot is a power
of two. Its exponent is the matching height, taken to be $\infty$
if no common pivot exists. For a fixed base admitting a pivot we
compute all subfamily heights in quotients of one marked finite
abelian $2$-group. As the base varies, every monotone function
$2^V\to\ZZ_{\ge0}\cup\{\infty\}$ on a finite set of labels occurs,
even with all selected Morita duals tensor equivalent to the base.

Every such function vanishing on the empty set also occurs as a
relative pivotal height in a connected fusion $2$-category.
Families of different heights can admit label-preserving
biequivalences on every proper full sub-bicategory.

We test simultaneous matching using degrees and twists in the
Drinfeld center. We construct a modular category whose Morita duals
are all sphericalizable. Each indecomposable module admits a matched
pivot of slope order at most two, yet two of them admit no common
matched pivot. Thus the fusion $2$-category of modules has no planar
pivotal structure. Minimal obstructions can be arbitrarily large
even when every simple object has a sphericalizable endomorphism
category.
\end{abstract}

\maketitle

\section{Introduction}
\setlength{\abovedisplayskip}{6pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{6pt plus 2pt minus 2pt}
\setlength{\abovedisplayshortskip}{4pt plus 2pt minus 1pt}
\setlength{\belowdisplayshortskip}{6pt plus 2pt minus 1pt}

\subsection{From intrinsic to relative pivotal height}
The existence of a spherical structure is an intrinsic property of a
fusion category. In \cite{Sh} we introduced pivotal height to
measure the obstruction to sphericality. Here we ask whether one can
choose pivotal structures compatibly across several Morita contexts,
even when every fusion category involved admits a spherical structure.

Let $\C$ be a fusion category over $\CC$. A \emph{pivot} is a
monoidal natural isomorphism $j:\id_\C\to(-)^{**}$. Its slope is the
tensor automorphism $s_j$ of the identity given by the ratio of the
left and right dimensions on simples. By \cite[Theorem~A]{Sh},
\[
 s_j(X)=\frac{d_j^L(X)}{d_j^R(X)},\qquad
 h(\C)=\min_{\substack{j\in\Piv(\C)\\
       \ord(s_j)\text{ a power of }2}}\log_2\ord(s_j).
\]
We set $\min\varnothing=\infty$. Thus $h(\C)=0$ precisely when
$\C$ is \emph{sphericalizable}, meaning that it admits a spherical
structure, and $h(\C)=\infty$ precisely when $\C$ has no pivot.

Let $\M$ be an indecomposable finite semisimple left $\C$-module
category. A pivot $j$ is \emph{matched} to $\M$ if $\M$ admits a
module trace for $j$. Such a trace assigns a nonzero weight
$d_\M(m)$ to each simple $m$. If $N_{Xm}^n$ is the multiplicity of
$n$ in $Xm$, applying trace compatibility to the identity gives
\begin{equation}\label{eq:weights}
    \sum_{n\in\Irr(\M)} N_{Xm}^n d_\M(n)=d_j^L(X)d_\M(m).
\end{equation}
Over $\CC$ a nonzero solution for all simple $X,m$ already gives
a module trace. We derive this from the full partial trace axiom
\eqref{eq:partial} in Section~\ref{sec:match}.

Schaumann asked whether a matched pivot always exists
\cite[after Definition~3.15]{Sch}. Etingof posed the question in
terms of the square of the antipode of a semisimple weak Hopf
algebra \cite[Question~2.20]{E}. A pivot matched to every module
category is called \emph{flexible} \cite[Definition~3.15]{Sch}.
This leads to the following question.

\begin{quote}\itshape
Given a family of module categories over a fusion category, how
complicated can the obstruction to a common matched pivot be?
\end{quote}

For a family $(\M_i)_{i\in V}$ over $\C$ and $S\subseteq V$, define
its \emph{matching height} by
\begin{equation}\label{eq:match}
 h(S)=\min\{k\in\ZZ_{\ge0}:\ \exists j\in\Piv(\C),\ s_j^{2^k}=1,\
       j\text{ matched to }\M_i\text{ for all }i\in S\}.
\end{equation}
We have $h(\varnothing)=h(\C)$. Height zero means that a spherical
pivot works throughout $S$. If a common pivot exists, the least
order of its slope is $2^{h(S)}$ (Proposition~\ref{prop:min}).
Thus $h(S)=\infty$ exactly when no common pivot exists.

We call $S$ a \emph{minimal obstruction at threshold $k$} if
$h(S)>k$ and $h(T)\le k$ for every $T\subsetneq S$. We use
the same convention for other height functions.

\subsection{A motivating example}\label{sec:example}
Suppose an invertible object $b$ fixes a simple object $m$ of $\M$.
Equation~\eqref{eq:weights} then forces $d_j^L(b)=1$. This simple
observation turns matching into a system of character equations
in our examples.

Consider three independent commuting involutions $\eps,x,y$.
Write $\delta$ for the character given by right dimensions on the
group they generate. Suppose every pivot satisfies
$\delta(\eps)=-1$, while the signs of $x$ and $y$ are free.
Let three module categories impose the respective requirements
\[
   \M_1:\ \delta(x)=1,\qquad
   \M_2:\ \delta(y)=1,\qquad
   \M_3:\ \delta(\eps xy)=1.
\]
Each pair admits a common sign character, as shown in
Figure~\ref{fig:three}. Multiplying all three equations would give
$\delta(\eps)=1$.

\begin{figure}[!ht]
\centering
\begin{tabular}{@{}lccc@{}}
\toprule
Selected modules & $\delta(x)$ & $\delta(y)$ & Matching height\\
\midrule
$\M_1,\M_2$ & $1$ & $1$ & $0$\\
$\M_1,\M_3$ & $1$ & $-1$ & $0$\\
$\M_2,\M_3$ & $-1$ & $1$ & $0$\\
All three & --- & --- & $\infty$\\
\bottomrule
\end{tabular}
\caption{A minimal obstruction involving three module categories.}
\label{fig:three}
\end{figure}

There is a finite-height version. Adjoin a generator $z$ of order $2^{r+1}$
for $r\ge1$ and replace the last equation by
$\delta(\eps z^{2^r}xy)=1$. On a pair we can still take
$\delta(z)=1$. On the triple we must have $\delta(z)^{2^r}=-1$.
Thus $\delta(z)$ has order $2^{r+1}$ and the slope
$\delta(z)^{-2}$ has order $2^r$. For instance, $r=1$ forces
$\delta(z)=\pm\sqrt{-1}$. The triple has matching height $r$ in
the realization below.

The prescribed sign is essential. For ordinary pointed examples
the trivial character works on every subgroup
\cite[Example~3.13]{Sch}, \cite[Example~2.7(4)]{E}.
We obtain $\eps$ from the sphericalization of a fusion category
with no pivot \cite{LZ}. The sign object of this sphericalization
has dimension $-1$ for every pivot by \cite[Proposition~2.2]{Sh}.
Independent pointed factors supply $x,y,z$. Modules over subgroup
algebras then make the displayed equations both necessary and
sufficient.

\Needspace{10\baselineskip}
\subsection{Representation and universality of matching heights}
For a finite abelian group $D$ and an element $x$ of order dividing
two, write
\[
             \htwo(x;D)=\sup\{k\ge0:x\in 2^kD\}.
\]
This is infinite precisely when $x=0$. Write
$\C^*_\M=\Fun_\C(\M,\M)^{\mop}$ for the Morita dual, where
$\mop$ reverses the tensor product.

\begin{major}[Representation and universality of matching heights]
\label{thm:match}
Let $V$ be a finite set.
\begin{enumerate}
\item[\textup{(i)}] \textup{(Representation.)}
Each fusion category $\C$ admitting a pivot determines a finite
abelian $2$-group $P$ with a marked involution $\eps$. To each
indecomposable $\C$-module $\M_i$ one can assign a subgroup $K_i\le P$
so that for every family $(\M_i)_{i\in V}$ and every $S\subseteq V$,
\[
       h(S)=\htwo\bigl(\bar\eps;P/\langle K_i:i\in S\rangle\bigr),
\]
where $\bar\eps$ denotes the image of $\eps$.
\item[\textup{(ii)}] \textup{(Universality.)}
Every monotone $f:2^V\to\ZZ_{\ge0}\cup\{\infty\}$ occurs as the
matching height of pairwise inequivalent indecomposable modules over
a single fusion category $\C$ of intrinsic height $f(\varnothing)$.
\item[\textup{(iii)}] \textup{(Morita duals.)}
In \textup{(ii)} one may require $\C^*_{\M_i}\simeq_\otimes\C$
for every $i\in V$.
\end{enumerate}
\end{major}

Part~(i) recovers the intrinsic height of \cite{Sh} at the empty
set. Each additional matching condition amounts to taking a quotient
of the same group. Theorem~\ref{thm:representation} constructs this
group from the slope of one pivot. Proposition~\ref{prop:compute}
recovers the subgroups from the module action matrices.

As the base varies, monotonicity is the only restriction.
For sphericalizable bases this statement has the following
form, since $h(\varnothing)=0$.

\begin{cor}[Filtrations of compatibility]\label{cor:filtration}
The families
\[
   \K_k=\{S\subseteq V:h(S)\le k\},\qquad
   \K_0\subseteq\K_1\subseteq\K_2\subseteq\cdots
\]
arising over sphericalizable bases are precisely the increasing
sequences of downward closed collections of subsets of $V$ containing
$\varnothing$.
\end{cor}
\begin{proof}
Monotonicity gives one direction. For the converse set
$f(S)=\min\{k:S\in\K_k\}$ and apply Theorem~\ref{thm:match}(ii).
\end{proof}

Thus each $\K_k$ is a simplicial complex on a subset of $V$.
A simplex that never appears has infinite height. For a constant
filtration one can even arrange that every pivot on the base is
spherical (Corollary~\ref{cor:faces}).

For (ii), Theorem~\ref{lem:blocks} represents normalized monotone
functions by marked quotients. Proposition~\ref{prop:formula} realizes
these quotients by modules, and Corollary~\ref{cor:intrinsic} allows
arbitrary initial height. For (iii), twisting the group algebras
changes the endofunctor categories
while leaving the matching equations unchanged. In particular,
Theorem~\ref{thm:negative} gives a rank-$192$ base and a rank-$48$
module with equivalent dual and no matched pivot. This answers
the question of Schaumann and Etingof negatively even for a Morita
autoequivalence of a sphericalizable category.

Fixing $\C$ limits the size of an obstruction. With
$d=\dim_{\FF}\Aut_\otimes(\id_\C)[2]$, Theorem~\ref{prop:helly}
gives, for every minimal obstruction $S$ at threshold $k$,
\[
      |S|\le d+1,\qquad |S|\le d\quad\text{if }h(S)<\infty .
\]
Both bounds are sharp. If $S$ is nonempty, $k=0$ and $h(S)=r<\infty$,
then $\rk(\C)\ge 2^{r+|S|}$. Each additional member of such a
minimal obstruction doubles this lower bound.

\subsection{Higher-order bicategorical obstructions}
The matching problem singles out the base $\C$. To see what this
choice entails, include the regular module $\C$ alongside the
$\M_i$. A common matched pivot gives compatible double-adjoint
comparisons on all module functors among these objects. Conversely,
such comparisons restrict to a single pivot at the regular object,
matched to each $\M_i$. For related descriptions using pivotal
Morita contexts and relative Serre functors see \cite{FGJS}.

What happens if we delete the regular object? In the rank-$192$
example the obstruction disappears. The sole remaining endomorphism
category is sphericalizable, although the original matching height
was infinite. This is why realizing a height function on a family
of objects with no distinguished base requires an additional argument.

Let $X_i$ be simple objects of a finite semisimple $2$-category.
A \emph{bicategorical pivot} on the full sub-bicategory on $S$
has identity object components. Its comparisons $u\to u^{RR}$ with
the double right adjoint are natural in $2$-morphisms and compatible
with units and composition. Define the \emph{relative pivotal height}
$H(S)$ to be the least $k\ge0$ for which such a pivot induces slopes
killed by $2^k$ on every corner $\End(X_i)$, $i\in S$. We put
$H(\varnothing)=0$ and use $\infty$ if no such $k$ exists.
At height zero the resulting pivots on the corners are spherical.
This condition concerns the traces in each endomorphism category.
We impose no sphericality axiom on a bicategory.

For module categories, writing $*$ for the regular module, we have
\[
            H(S)\ \le\ H(S\cup\{*\})=h(S)
            \qquad(S\subseteq V)
\]
by Theorem~\ref{prop:bridge}. To make equality hold throughout, we
use central invertible objects. Their actions on the selected
modules commute with every connecting module functor.
Consequently a pivot on the selected objects forces the dimensions
of these actions to agree. These dimensions recover the character equations even after deleting $*$.

\begin{major}[Bicategorical universality and higher-order obstructions]
\label{thm:bicat}\leavevmode
\begin{enumerate}
\item[\textup{(i)}] Every monotone function $f$ in
Theorem~\ref{thm:match}(ii) with $f(\varnothing)=0$ occurs
as the relative pivotal height $H$ on pairwise inequivalent simple
objects of a connected fusion $2$-category. If $f$ vanishes on
singletons, the chosen corners can all be taken tensor equivalent.
\item[\textup{(ii)}] For $n=|V|\ge2$ and
$r\in\ZZ_{\ge1}\cup\{\infty\}$, one can take $n$ such objects with
tensor equivalent sphericalizable corners and
\[
         H(S)=0\quad(S\subsetneq V),\qquad H(V)=r .
\]
For $n\ge3$ there is a second family in the same ambient category
with $H'(V)=0$ such that, for each proper $S\subset V$, the full
sub-bicategories on $S$ are biequivalent by a label-preserving
biequivalence.
\end{enumerate}
\end{major}

Part (i) prescribes a numerical invariant. The last assertion of
(ii) compares the full sub-bicategories themselves. Its proof uses
a separate change of coordinates for each deletion, with no
compatibility assumed on overlaps. Thus the biequivalence types of
all proper full sub-bicategories, taken separately, cannot determine
whether the family admits a pivot.

In this theorem the selected objects need not be closed under
condensation or the external tensor product. We work with the
underlying bicategory. A planar pivotal structure in the sense of
Douglas and Reutter \cite[Definition~2.2.1]{DR} supplies coherent
adjunction data and in particular induces our comparisons.
We only use this implication. Compatibility with the external
tensor product and duals for objects enter their stronger notion of
pivotal fusion $2$-category \cite[Definition~2.2.4]{DR}, for which
the induced pivots on simple corners are spherical
\cite[Lemma~2.1]{Chen}.

\subsection{Global pivotal compatibility}
Theorem~\ref{thm:bicat} specifies only some of the objects in a
completion. Could one rule out these obstructions by requiring
every fusion category in the entire Morita class to admit a
spherical structure?

For a braided fusion category $\B$, the connected fusion
$2$-category $\operatorname{Mod}(\B)$ has the indecomposable
module categories as its simple objects. Their endomorphism
categories are the Morita duals up to tensor reversal.
In Chen's example \cite[Corollary~3.1]{Chen} a single such
endomorphism category has no pivot. See also \cite[\S6]{Xu} for
the problem of extending pivotal data across condensation. The next theorem separates
the obstruction to compatibility from the intrinsic obstruction
at every simple object.

\Needspace{12\baselineskip}
\begin{major}[Global obstruction to pivotal compatibility]\label{thm:F}
There exists a modular category $\B$ over $\CC$ with the following
properties.
\begin{enumerate}
\item[\textup{(i)}] Every Morita dual of $\B$ is sphericalizable.
\item[\textup{(ii)}] Every indecomposable $\B$-module category admits a
matched pivot of slope order at most two. For some module category
the minimum is two.
\item[\textup{(iii)}] There are two indecomposable $\B$-module categories
which each admit a matched spherical pivot but admit no common
matched pivot.
\item[\textup{(iv)}] The connected fusion $2$-category
$\operatorname{Mod}(\B)$ admits no planar pivotal structure.
\end{enumerate}
\end{major}

In particular, $\B$ has no flexible pivot. The failure is already
visible on two modules together with the regular object. The hard
part of the construction is to control modules outside this list.

To see how (i) and (iii) can coexist, fix a spherical pivot $j_0$
on a fusion category $\C$. Let $L_i$ be the Lagrangian algebra in
$Z(\C)$ corresponding to $\M_i$, and let $\theta$ be the induced
ribbon twist. Put
\[
             W=\univ(Z(\C)),\qquad G=\univ(\C)_{\ab},
\]
where $\univ$ denotes the universal grading group.
For a simple constituent $X\subset L_i$, write $w_X\in W$ for its
degree in the center and $g_X\in G$ for the common degree of the
simple summands of its underlying object in $\C$.
The twist $\theta_X$ is a sign. For a selection $S$, the two
questions impose the following conditions on the indices $i\in S$.

\begin{center}
\begin{tabular}{@{}p{.405\linewidth}p{.55\linewidth}@{}}
\toprule
Question & Character condition for all $X\subset L_i$\\
\midrule
Is each $\C^*_{\M_i}$ sphericalizable?
& For each $i$, some $\eta_i:W\to\{\pm1\}$ has $\eta_i(w_X)=\theta_X$.\\[3pt]
Is there a common matched pivot?
& One $\chi:G\to\CC^\times$ satisfies $\chi(g_X)=\theta_X$ for all $i$.\\
\bottomrule
\end{tabular}
\end{center}

In the first row the choices are independent. They exist for
\emph{all} duals precisely when the twist is trivial on every
connected \'etale algebra supported in $2W$
(Theorem~\ref{thm:E}). In the second row the same character must
work throughout the family. More precisely, by
Theorem~\ref{thm:twists} the solutions are exactly the changes of
pivot $j_0\mapsto j_0\chi$ giving simultaneous matching. Imposing
$\chi^{2^{k+1}}=1$ tests $h(S)\le k$. Equivalently, failure at
threshold $k$ has a witness consisting of one simple $X_i\subset L_i$
per index, with
\[
             \sum_{i\in S}g_{X_i}\in 2^{k+1}G,\qquad
             \prod_{i\in S}\theta_{X_i}=-1.
\]
For a modular base, a simple of bidegree $(a,b)$ in
$\C\bo\C^{\rev}$ has $g_X=a+b$.

In Part~\ref{part:three} we apply these two tests to two symplectic
factors from the construction of Lin and Zheng \cite[\S3]{LZ}
and a pointed factor. Galois conjugation in one symplectic factor
produces a negative dimension. The pointed factor supplies characters
that can correct the dimension for an individual module. One of our
two modules forces the character to be trivial, while the other
requires the value $-1$ on a specified line. This gives (iii).
The regular object then forces a common choice in any planar
pivotal structure, proving (iv).

Finally, Theorem~\ref{thm:large} combines the two phenomena.
For every $n\ge3$ a connected fusion $2$-category with all simple corners
sphericalizable contains a family of $n$ objects of infinite
relative pivotal height whose proper subfamilies have height zero.
Each proper subfamily is again biequivalent to its counterpart in
a family of height zero. The assertion concerns minimality under
inclusion within the specified family.
\part{Relative pivotal heights}\label{part:one}

\section{The structure of matched pivots}\label{sec:match}

We begin with a fixed base. The group of changes of pivot controls
both the existence of a common pivot and the number of modules needed
to witness failure. In Sections~\ref{sec:real} and~\ref{sec:algebra}
we describe all the obstructions over one base and then vary the
base to prescribe them.

\subsection{Module traces and matching}
We work over $\CC$ with finite semisimple left module categories,
indecomposable unless otherwise specified. Write $X\subset Y$ for
a simple summand and $\rk(\M)$ for the number of simple classes. Tensorators, associators and the canonical
comparisons of duals are understood. We use left duals and put
\[
 d_j^R(X)=\mathrm{ev}_{X^*}(j_X\otimes\id_{X^*})\mathrm{coev}_X,
 \qquad d_j^L(X)=d_j^R(X^*),\qquad
 s_j(X)=d_j^L(X)/d_j^R(X)
\]
for $X$ simple. Both dimensions are nonzero. The last formula defines
a tensor automorphism of the identity \cite[\S4C]{BV}. Write
\[
       A=\Aut_\otimes(\id_\C),\qquad A[m]=\{a\in A:a^m=1\}.
\]
The group $A$ is the character group of the universal grading group
$\univ(\C)$ \cite[Proposition~3.9]{GN}. In particular it is finite abelian.
Pivots, when they exist, form a torsor for $A$, and
\begin{equation}\label{eq:change}
                       s_{ja}=s_j a^{-2}.
\end{equation}

For a left $\C$-module category $\M$ abbreviate the action of $X$
on $m$ to $Xm$. A trace on $\M$ consists of linear forms
$\Theta_m:\End_\M(m)\to\CC$ for which the pairings
$(f,g)\mapsto\Theta_m(gf)$ on $\Hom(m,n)\times\Hom(n,m)$
are symmetric under interchange and nondegenerate. Such a trace is
specified by nonzero weights $\theta_m=\Theta_m(\id_m)$ on the
simple classes, using the ordinary matrix trace on each multiplicity
space. A \emph{module trace} for $j$ is a trace satisfying
\begin{equation}\label{eq:partial}
  \Theta_{Xm}(f)=\Theta_m(\ptr^L_{X,j} f)
               \qquad(f\in\End_\M(Xm)).
\end{equation}
With evaluation $X^*\otimes X\to\one$, the left partial trace is
\[
 \ptr^L_{X,j}(f)=(\mathrm{ev}_X\otimes1_m)(1_{X^*}\otimes f)
 (1_{X^*}\otimes j_X^{-1}\otimes1_m)(\mathrm{coev}_{X^*}\otimes1_m).
\]
In particular the regular left module has trace $\tr_j^L$
\cite[(3.24), Definition~3.7 and Remark~3.8]{Sch}.

To compare with \cite[Definition~2.1 and Proposition~2.4]{E}, write
the action of $X$ as a matrix of vector spaces
$V_{nm}=\Hom_\M(n,Xm)$. Its dual is the transpose dual. Using
ordinary biduality, let $J_{nm}$ be the operator on $V_{nm}$
induced by $j_X$. For simple $m$ the displayed contraction is the
scalar $\sum_n\operatorname{Tr}(J_{nm}^{-1}f_n)$, where $f_n$ is
the block of $f$ on $V_{nm}$. Thus \eqref{eq:partial} for all $f$
is equivalent to $J_{nm}\theta_n=\theta_m\id_{V_{nm}}$.
This says exactly that the scalars $\theta_m$ trivialize the module
constraint of the identity functor defined by $j$.

We write $\Piv_{\M}(\C)$ for the set of pivots admitting such a
trace. Taking $f=\id_{Xm}$ gives \eqref{eq:weights} with
$d_\M(m)=\theta_m$. Projections onto individual summands of $Xm$ give
more precise information about the variation of the trace with $j$.

\smallskip
\noindent\textbf{The dimension matrix.}
We record the trace computation in our conventions, with indices
transposed relative to \cite[Propositions~5.4, 5.6 and 5.7]{Sch}.
Write $[m,n]$ for the internal Hom representing
$X\mapsto\Hom_\M(Xm,n)$. Put $d_X=d_j^L(X)$ and
\begin{equation}\label{eq:matrix}
 Q_{mn}=d_j^L([m,n])=\sum_{X\in\Irr(\C)}N_{Xm}^n d_X,\qquad
 D_\C=\sum_X d_Xd_{X^*}=\dim(\C)\ne0
\end{equation}
by \cite[Theorem~2.3]{ENO}. Each row is the weight vector of the
cyclic forms obtained by pulling $\tr_j^L$ back along $[m,-]$.
Rigidity gives $[m,Xn]\simeq X\otimes[m,n]$ compatibly with the
action, so these forms satisfy \eqref{eq:partial}
\cite[Lemma~3.6]{Sch}. They may be zero. If one simple weight
vanishes, applying \eqref{eq:partial} to summand projectors shows
that all weights vanish by indecomposability. Two nonzero systems
are proportional, since one can cancel a chosen weight by taking
a linear combination.

Now let $\theta$ be any nonzero solution of \eqref{eq:weights}.
Rigidity gives $N_{Xm}^n=N_{X^*n}^m$, whence
\begin{equation}\label{eq:matrixaction}
     \sum_m\theta_m Q_{mn}
        =\sum_X d_X\sum_m N_{X^*n}^m\theta_m
        =D_\C\theta_n .
\end{equation}
Thus $\theta$ is a linear combination of the rows and gives a
module trace. Every column is nonzero by \eqref{eq:matrixaction}.
Since $d^L_{js_j}(X)=d_{X^*}$, the matrix for $js_j$ is $Q^{\mathsf t}$.
Applying the row argument to this pivot shows that $js_j$ is matched
and every entry of $Q$ is nonzero. Proportionality of the rows gives
rank one. Its unique nonzero eigenvalue is $D_\C$ by
\eqref{eq:matrixaction}, so $\operatorname{Tr}Q=D_\C$. If $j$ is unmatched, $Q=0$
by the row argument. Compare \cite[Lemma~2.15 and Proposition~2.18]{E}.

\subsection{Cosets of matched pivots}
For a module $\M$ let $B_\M$ consist of all $a\in A$ for which
there are scalars $b_m\in\CC^\times$ on the simple classes satisfying
\begin{equation}\label{eq:ratio}
             b_n=a_X^{-1} b_m\qquad(n\subset Xm,\ X,m\text{ simple}).
\end{equation}
Here $a_X$ denotes the scalar on $X$. Multiplication of the systems
of scalars shows that $B_\M$ is a subgroup. We recall the change
of pivot calculation
of \cite[Example~2.12]{E} and \cite[Remark~3.8]{CJN}. The inverse
in \eqref{eq:ratio} comes from closing the left tensor factor.

\begin{lemma}\label{lem:coset}
For $j\in\Piv_{\M}(\C)$ one has
\[
             \Piv_{\M}(\C)=jB_\M,\qquad s_j\in B_\M.
\]
\end{lemma}
\begin{proof}
Suppose that $j$ and $ja$ have module trace weights $\theta_m$
and $\theta'_m$, respectively. For $X$ simple the left partial trace
for $ja$ is $a_X^{-1}$ times that for $j$. Apply \eqref{eq:partial}
to a projector onto one copy of $n\subset Xm$ for $m$ simple.
Its partial trace is scalar on $m$, so
$\theta'_n/\theta'_m=a_X^{-1}\theta_n/\theta_m$.
Thus $b_m=\theta'_m/\theta_m$ satisfies \eqref{eq:ratio}.
Conversely, given such scalars,
multiply the old weights by $b_m$. All blocks of $\End(Xm)$ have their
weights multiplied by the same scalar $a_X^{-1}b_m$. This proves
\eqref{eq:partial} for simple $X,m$ and arbitrary $f$. For direct sums
only diagonal terms contribute to the two traces.

By the dimension matrix calculation, $js_j$ is matched whenever
$j$ is matched. The coset formula now gives $s_j\in B_\M$.
\end{proof}

\subsection{The \texorpdfstring{$2$}{2}-primary reduction}
The definition \eqref{eq:match} tests only powers of two. The
inclusion $s_j\in B_\M$ ensures that this test detects the existence
of a common pivot even when the given pivot has slope of mixed order.

\begin{prop}\label{prop:min}
If the family on $S$ admits a common matched pivot $j$, put
$B=\bigcap_{i\in S}B_{\M_i}$, taking $B=A$ for $S=\varnothing$.
Then the possible slopes are precisely $s_j B^2\subseteq B$.
Their least order is $2^{h(S)}$. In particular $h(S)=\infty$ if and
only if there is no common matched pivot.
\end{prop}
\begin{proof}
The common pivots form $\bigcap_{i\in S}jB_{\M_i}=jB$ by
Lemma~\ref{lem:coset}. Their slopes form $s_j B^2$ by
\eqref{eq:change}, and $s_j$ itself belongs to $B$.
Squaring is bijective on the odd part of $B$. Thus one can remove
the odd part of any slope in the coset without changing its $2$-part.
It follows that the minimum order is a power of two and hence equals
$2^{h(S)}$.
\end{proof}

\subsection{Quantitative bounds on minimal obstructions}
Fix a nonnegative integer $k$. For a minimal obstruction $S$ at
threshold $k$, every proper subset passes the test $h\le k$. We use
the pivots witnessing this fact to bound $|S|$.

\begin{theorem}[Bounds for a fixed base]\label{prop:helly}
Let $d=\dim_{\FF}\Aut_\otimes(\id_\C)[2]$. Every minimal obstruction
$S$ at threshold $k$ satisfies
\[
             |S|\le d+1,\qquad
             |S|\le d\quad\text{if }h(S)<\infty .
\]
If $S\ne\varnothing$, $k=0$ and $h(S)=r<\infty$, then
$\rk(\C)\ge 2^{r+|S|}$.
\end{theorem}
\begin{proof}
We may assume $S\ne\varnothing$. By minimality there are base pivots
of slope killed by $2^k$. They form a torsor for $A[2^{k+1}]$ by
\eqref{eq:change}. In this torsor the pivots matched to any one
module form the empty set or a coset of $B_{\M_i}\cap A[2^{k+1}]$
for the module $\M_i$, by Lemma~\ref{lem:coset}.
An empty set gives $|S|=1$. Otherwise the first inequality is the
Helly bound for cosets of a finite abelian $2$-group
\cite[Lemma~2.2]{DS}, since the group has $2$-rank $d$.

For the second inequality take a joint pivot $j_*$ on $S$ with slope
order $2^{h(S)}$. For each $i\in S$ choose $j_i$ of slope killed by
$2^k$ matched to the family omitting $i$. Write $j_i=j_*a_i$.
Each $a_i$ has $2$-power order by \eqref{eq:change}. For fixed $i$,
$B_{\M_i}$ contains every $a_l$ with $l\ne i$. It excludes $a_i$,
since otherwise $j_i$ would witness $h(S)\le k$.
In a relation $\prod a_i^{e_i}=1$, an odd $e_i$ would therefore give
$a_i\in B_{\M_i}$, since raising to an odd power is an automorphism
of $D=\langle a_i:i\in S\rangle$.
Hence the images of the $a_i$ are independent
modulo squares of $D$. Thus
$|S|=\dim_{\FF}D[2]\le d$.

For $k=0$ all $a_i^2=s_{j_*}$ have order $2^r$. Therefore
$|D|=|D/D^2||D^2|=2^{|S|+r}$. Each universal degree occurs on a
simple object, so $\rk(\C)\ge|\univ(\C)|\ge |A|\ge |D|$.
\end{proof}

We will see in Section~\ref{sec:sharp} that both bounds on $|S|$
are attained.

\section{An algebraic model for compatibility obstructions}\label{sec:real}
\subsection{Marked finite abelian groups}
The equations in Section~\ref{sec:example} require a character to
take the value $-1$ on one distinguished involution and to be trivial
on a list of subgroups. Passing to a quotient keeps track of all
these conditions at once.

We use $\htwo$ from the introduction also for groups written
multiplicatively, with $2^kD$ denoting the subgroup of $2^k$th powers.

Let $P$ be finite abelian with a distinguished involution $\eps$.
For subgroups $(K_i)_{i\in V}$ and $S\subseteq V$, set
\[
 P_S=P/\langle K_i:i\in S\rangle,\qquad
 \bar\eps=\text{image of }\eps\text{ in }P_S.
\]
For $k\ge0$ we have
\begin{equation}\label{eq:character}
\begin{aligned}
 \htwo(\bar\eps;P_S)\le k
 &\iff \bar\eps\notin 2^{k+1}P_S\\
 &\iff \exists\,\delta:P\to\CC^\times,\quad
   \delta(\eps)=-1,\quad\delta^{2^{k+1}}=1,\quad
   \delta|_{K_i}=1\ (i\in S),
\end{aligned}
\end{equation}
where $\delta$ is a character. Indeed characters of
$P_S/2^{k+1}P_S$ separate points, and a character detecting
$\bar\eps$ must take value $-1$ there. This is the character test
of \cite[Theorem~A]{Sh} applied to the marked quotient.

\subsection{Representation over a fixed base}
For a finite abelian group $A$ let $\widehat A$ be its character
group and $A_{(2)}$ its $2$-primary subgroup. Take
$A=\Aut_\otimes(\id_\C)$. We extend the
description of the intrinsic height in \cite{Sh} to all the
subfamilies over $\C$ at once.

\begin{theorem}[Marked quotient representation]\label{thm:representation}
Let $\C$ be a fusion category admitting a pivot. There is a finite
abelian $2$-group $P$ of order $2|A_{(2)}|$ with an involution $\eps$,
depending only on $\C$ up to marked isomorphism. To each
indecomposable $\C$-module $\M_i$ one can assign a subgroup $K_i\le P$
such that for every finite family and every selection $S$,
\begin{equation}\label{eq:representation}
        h(S)=\htwo\bigl(\bar\eps;P/\langle K_i:i\in S\rangle\bigr).
\end{equation}
If $\C$ is sphericalizable, one may take
$P=(\widehat A)_{(2)}\times\{\pm1\}$ and $\eps=(1,-1)$.
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{thm:representation} and Theorem~\ref{thm:match}(i)]
Fix a pivot $j_0$ and put $s=s_{j_0}$. Use the extension of
\cite[Proposition~3.3]{Sh}, written multiplicatively,
\[
 \widetilde P=\{(\gamma,t)\in\widehat A\times\CC^\times:
                       t^2=\gamma(s)\},\qquad \eps=(1,-1).
\]
The characters taking value $-1$ on $\eps$ are precisely
\[
  \delta_a(\gamma,t)=\gamma(a)t^{-1}\quad(a\in A),\qquad
  \delta_a^{-2}(\gamma,t)=\gamma(s_{j_0a}).
\]
Indeed the coordinate $t^{-1}$ detects $\eps$. Dividing by this
character gives a character of $\widehat A$, hence evaluation at
a unique $a\in A$. The second formula follows from
$t^2=\gamma(s)$ and \eqref{eq:change}.
In particular $\delta_a^{2^{k+1}}=1$ if and only if
$s_{j_0a}^{2^k}=1$.

If $\M_i$ admits no matched pivot, put
$\widetilde K_i=\langle\eps\rangle$. Otherwise write its matching
set as $j_0a_iB_i$ with $B_i=B_{\M_i}$. By Lemma~\ref{lem:coset},
$s a_i^{-2}\in B_i$. Hence $\gamma(a_i)^2=\gamma(s)$ on the
annihilator $B_i^\perp$, and we may take
\begin{equation}\label{eq:matchinggraph}
 \widetilde K_i=\{(\gamma,\gamma(a_i)):\gamma\in B_i^\perp\}
                      \le\widetilde P .
\end{equation}
This graph is independent of the coset representative. Since $(B_i^\perp)^\perp=B_i$, $\delta_a$ is trivial on it exactly when $a\in a_iB_i$.
Replacing $j_0$ by $j_0b$ transports the mark and all these subgroups
by $(\gamma,t)\mapsto(\gamma,t/\gamma(b))$.

Now \eqref{eq:character} gives \eqref{eq:representation} with
$\widetilde P,\widetilde K_i$. All characters tested there kill the
odd part, so we may project the group and subgroups to
$P=\widetilde P_{(2)}$. The projection to $\widehat A$ before this
reduction is surjective with kernel $\langle\eps\rangle$, giving the
asserted order. If $j_0$ is spherical then $s=1$ and the graphs
in \eqref{eq:matchinggraph} are graphs of sign characters.
\end{proof}

If the base has no pivot, all heights are infinite. In this case
\eqref{eq:representation} holds with $P=0$ and the zero mark.
We next ask which functions occur when the marked group varies.

\subsection{Elementary obstruction blocks}
We construct a family whose height jumps from $0$ to $r$ when
we impose the last missing equation. Take a nonempty ordered set
$E=\{i_1,\ldots,i_m\}$ and a value
$r\in\ZZ_{\ge1}\cup\{\infty\}$. Write $C_\ell$ for the cyclic group of
order $\ell$. Let $W_E=C_2^{m-1}$ have basis
$w_1,\ldots,w_{m-1}$. For $r<\infty$ put $N=2^r$,
$Z_E=\langle z_E\rangle=C_{2N}$ and $q_E=\eps z_E^N$. For
$r=\infty$ put $Z_E=1$ and $q_E=\eps$. In
$\langle\eps\rangle\times W_E\times Z_E$ set
\begin{equation}\label{eq:circuit}
 t_{E,i_j}=w_j\quad(j<m),\qquad
 t_{E,i_m}=q_E w_1\cdots w_{m-1}.
\end{equation}
For $m=1$ this gives the single generator $q_E$.

We require $\delta(\eps)=-1$ throughout. On any proper subset of $E$
the equations $\delta(t_{E,i})=1$ admit a sign character trivial on
$Z_E$. Indeed the selected projections to $W_E$ are independent.
Give each selected basis vector value $1$ and the product value $-1$
if the last label is selected. These prescriptions extend to $W_E$.
For $m=1$ there are no equations on the proper subset.

On all of $E$, multiplication gives $\delta(q_E)=1$.
For $r=\infty$ this is impossible. Otherwise
$\delta(z_E)^N=-1$, so $\delta(z_E)$ has order $2N$. The value
$\exp(\pi\sqrt{-1}/N)$ and the trivial character of $W_E$ give a solution.

Thus the quotient by the selected lines $\langle t_{E,i}\rangle$
has marked height $r$ for the full selection and zero for every
proper selection.

\subsection{Universality of marked quotient heights}
We use independent factors for the different subsets, with the
same marked involution in every equation involving a sign.

\begin{theorem}[Universality of marked quotient heights]\label{lem:blocks}
Let $V$ be finite and let
$f:2^V\to\ZZ_{\ge0}\cup\{\infty\}$ be monotone with $f(\varnothing)=0$.
There exist a finite abelian $2$-group $P^0=\langle\eps\rangle\times
G_0$ with $\eps$ of order two and pairwise distinct elementary abelian
subgroups $K_i^0$ such that
\[
    \htwo\bigl(\bar\eps;P^0/\langle K_i^0:i\in S\rangle\bigr)=f(S)
                       \qquad(S\subseteq V).
\]
\end{theorem}
\begin{proof}
Write $\E$ for the
sets $\varnothing\ne E\subseteq V$ at which $f(E)$ is strictly
larger than every proper-subset value. Put $r_E=f(E)$. Descending
to a minimal subset of the same value shows that
\begin{equation}\label{eq:max}
 f(S)=\max\bigl(\{0\}\cup\{r_E:E\in\E,\ E\subseteq S\}\bigr).
\end{equation}
Use \eqref{eq:circuit} separately for each $E\in\E$ with
$r=r_E$, taking independent cyclic factors and the same $\eps$.
Adjoin independent involutions $p_i$ and put
\[
 G_0=\prod_{E\in\E}(W_E\times Z_E)\times
                   \prod_{i\in V}\langle p_i\rangle,\qquad
 K_i^0=\langle p_i,\ t_{E,i}: E\in\E,\ i\in E\rangle .
\]
The coordinates $p_i$ distinguish the subgroups. The displayed
generators of each $K_i^0$ are independent. Indeed, every nonsingleton
generator has a nontrivial projection to its own $W_E$, and the
possible remaining singleton generator is nontrivial.

Every $E\subseteq S$ in \eqref{eq:max} forces the corresponding
lower bound by the product of its equations. If $f(S)$ is finite,
use the cyclic solution for each fully selected $E$ and the sign
solution for every proper selection in $E$. These are characters
on independent factors of $G_0$. Give all $p_i$ value $1$ and assign
the common $\eps$ value $-1$ once. The resulting character is trivial
on all the selected subgroups and its order divides $2^{f(S)+1}$.
The test \eqref{eq:character} gives the upper bound.
\end{proof}

\Needspace{13\baselineskip}
\section{Categorical realization}\label{sec:algebra}

We now realize the characters in Theorem~\ref{lem:blocks} that
detect the mark as right dimensions of invertible objects. Each subgroup $K$ gives a module category over
a twisted group algebra $L(K,\alpha)$. The matching condition depends only
on $K$. This leaves us free to choose $\alpha$ to control the dual.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Data & Effect on the construction\\
\midrule
Subgroup $K$ & Determines the set of matched pivots\\
Cocycle $\alpha$ & Specifies the multiplication on $L(K,\alpha)$\\
Commutator $\beta$ & Determines the morphisms between right tensor functors\\
$\rad\beta=1$ & Makes the Morita dual tensor equivalent to the base\\
\bottomrule
\end{tabular}
\end{center}

\subsection{The rigid negative sign from sphericalization}
Let $\F$ be a fusion category admitting no pivotal structure.
We use the sphericalization $\T=\widetilde\F$ with its canonical
spherical pivot. Recall that its objects are pairs $(X,\phi)$ with
$\phi:X\to X^{**}$ invertible and $\phi^{**}\phi$ equal to the
Radford isomorphism of $X$. Every simple has two lifts exchanged by
$\eps=(\one,-1)$ \cite[\S2.2]{Sh}. Thus $\rk(\T)=2\rk(\F)$.

The object $\eps$ has a central lift. The unit interchange in $\F$
is a morphism of lifts, since tensoring on either side negates $\phi$.
The hexagon and the coherence of $\eps^2\simeq\one$ follow after
forgetting to $\F$, a faithful tensor functor. The self-braiding
is $+1$. The canonical dimension of $\eps$ is $-1$. A pivot changing
this dimension would give a tensor automorphism $a$ of $\id_\T$
acting by $-1$ on $\eps$. For a simple lift $(X,\phi)$ the map
$a_{(X,\phi)}\phi$ would then be independent of the choice between
$\phi$ and $-\phi$. These maps extend by semisimplicity to a pivot
of $\F$, since $a$ respects every summand of a tensor product of
lifts \cite[Proposition~2.2]{Sh}. This contradiction gives
\begin{equation}\label{eq:sign}
                d_j^L(\eps)=d_j^R(\eps)=-1\qquad(j\in\Piv(\T)).
\end{equation}

Let $G$ be a finite abelian group. To allow an extra factor in
Part~\ref{part:two}, put
\[
  \A=\T\bo\D\bo\vct_G,\qquad P=\langle\eps\rangle\times G,
\]
where $\D$ is a fusion category admitting a spherical structure and may be $\vct$.
We use the trivial associator and ordinary symmetry on $\vct_G$.
The indicated central lifts of $P$ have coherent group multiplication
and trivial mutual crossings in the group bases. Denote their
half-braidings by $\sigma_{t,x}:tx\to xt$. Every nonidentity element
of $P$ moves every simple of $\A$, either by its $G$-degree or by
exchange of lifts.

Thus the right dimensions of any pivot on $\A$ define a character
$\delta$ of $P$ with $\delta(\eps)=-1$. Conversely every such
character occurs. Take the product of the chosen spherical pivots on
$\T$ and $\D$ with the pivot of right dimensions $\delta|_G$ on
$\vct_G$. The resulting slope has order $\ord(\delta^2)$, since its
restriction to $G$ is $\delta^{-2}$ and its other factors are trivial.

\subsection{Group algebras and module traces}
For a subgroup $K\le P$ and a normalized $2$-cocycle
$\alpha:K\times K\to\CC^\times$, put
\[
  L=L(K,\alpha)=\bigoplus_{t\in K}t,\qquad
  \mu_{s,t}=\alpha(s,t)\id_{st},\qquad
  \M(K,\alpha)=\A_L .
\]
Here $\A_L$ denotes the category of right $L$-modules. The multiplication is associative by the
cocycle equation. The algebra is separable. A bimodule section of
multiplication has component $|K|^{-1}\alpha(s,t)^{-1}$ from $st$
to $s\otimes t$, as follows by the same equation. The free module
$Qx=xL$ satisfies
\begin{equation}\label{eq:free}
 \Hom_{\A_L}(Qx,Qy)\simeq\bigoplus_{t\in K}\Hom_\A(x,yt).
\end{equation}
For simple $x$ this gives $\End(Qx)=\CC$. Every simple module is
a summand of a free module and hence is free on a simple. Their
classes are the $K$-orbits. The simple $L$ generates the module
category, which is therefore indecomposable of rank $\rk(\A)/|K|$.
The stabilizer in $P$ of every simple module class is $K$, because
each $t\in P$ is central and the action on simple classes of $\A$
is free. In particular different subgroups give inequivalent modules.

The following criterion extends the pointed calculation in
\cite[Example~3.13]{Sch} and \cite[Example~2.7(4)]{E}.

\begin{lemma}\label{lem:trace}
A pivot $j$ of $\A$ is matched to $\M(K,\alpha)$ if and only if
$d_j^R(t)=1$ for every $t\in K$.
\end{lemma}
\begin{proof}
For $t\in K$ we have $tL\simeq L$ as right modules. Applying
\eqref{eq:partial} at $\id_{tL}$ gives
$\theta_L=d_j^L(t)\theta_L$. Since $\theta_L\ne0$ and $t$ is
invertible, this forces $d_j^R(t)=d_j^L(t)=1$.

Conversely let $U:\A_L\to\A$ be the forgetful left module functor.
Put $\Theta_m(f)=\tr_j^L(Uf)$. This is cyclic. For every
$f\in\End_{\A_L}(xm)$,
\[
 \Theta_{xm}(f)=\tr_j^L(\ptr^L_{x,j}(Uf))
               =\tr_j^L(U(\ptr^L_{x,j} f))
               =\Theta_m(\ptr^L_{x,j} f).
\]
The middle equality uses compatibility of module functors with
partial traces \cite[Lemma~3.6]{Sch}. On the simple $Qx$ we get
$\Theta_{Qx}(\id)=\sum_{t\in K}d_j^L(xt)=|K|d_j^L(x)\ne0$.
Thus the trace pairing is nondegenerate on every matrix block.
\end{proof}

\begin{prop}\label{prop:formula}
For a family $\M_i=\M(K_i,\alpha_i)$ over $\A$ with $K_i\le P$,
the matching height is
\begin{equation}\label{eq:quot}
        h(S)=\htwo(\bar\eps;P_S),\qquad
        P_S=P/\langle K_i:i\in S\rangle.
\end{equation}
\end{prop}
\begin{proof}
If $h(S)\le k$, a witnessing pivot has right dimensions $\delta$
on $P$ trivial on all selected subgroups by Lemma~\ref{lem:trace}.
Its slope on $b\in P$ is $\delta(b)^{-2}$, so
$\delta^{2^{k+1}}=1$. Conversely, any character as in
\eqref{eq:character} gives the product pivot above. It is matched
to the selected modules and its slope is killed by $2^k$.
Apply \eqref{eq:character}.
\end{proof}

\subsection{Twisting and Morita autoequivalences}
Write $\End_\A(\M)=\Fun_\A(\M,\M)$ with composition as product.
Our convention for the Morita dual is
$\A^*_\M=\End_\A(\M)^{\mop}$, where $\mop$ reverses products.
We will obtain an equivalence with $\A$ by letting objects of
$\A$ act on $\M$ from the right.

Put $\beta(s,t)=\alpha(s,t)/\alpha(t,s)$. This is an alternating
bicharacter. Let $\rad\beta$ denote the subgroup pairing trivially
with all of $K$. The next calculation is the central version of
the pointed induction calculation in \cite[Proposition~5.5]{DN}.

\Needspace{9\baselineskip}
\begin{lemma}\label{lem:ind}
There is a tensor functor
\[
 \A^{\mop}\longrightarrow\End_\A(\M(K,\alpha)),\qquad
 x\longmapsto R_x,\quad R_x(m)=mx ,
\]
with
\begin{equation}\label{eq:rad}
 \Hom_{\End_\A(\M(K,\alpha))}(R_x,R_y)
       \simeq\bigoplus_{t\in\rad\beta}\Hom_\A(x,yt).
\end{equation}
In particular if $\beta$ is nondegenerate, the Morita dual is tensor
equivalent to $\A$.
\end{lemma}
\begin{proof}
The right action on $mx$ is
\[
 mxL\xrightarrow{\,1_m\otimes\sigma_{L,x}^{-1}\,}mLx
       \xrightarrow{\,\rho_m\otimes1_x\,}mx .
\]
The multiplication and unit are central morphisms, so this is a
right action. The module constraint is reassociation. The hexagon
gives $R_xR_y\simeq R_{yx}$ with the required coherence.

Evaluation at $L$ identifies module transformations with bimodule
maps $R_x(L)\to R_y(L)$. Indeed a right module map at $L$ determines
the maps on $aL$ by tensoring with $a$. Naturality for multiplication
$LL\to L$ requires left linearity. This suffices since any map
$aL\to bL$ factors as the free extension of $a\to bL$ followed
by $1_b\otimes\mu$. The free modules generate under retracts.

Under $\sigma_{L,x}:Lx\to xL$ the left $s$-action is
$(1_x\otimes\mu_{s,-})(\sigma_{s,x}\otimes1_L)$. By \eqref{eq:free}
a right module map is determined by components $f_t:x\to yt$.
Test left linearity on $sx$ at the unit of $L$. Its two sides in
the $yst$ summand are
\[
 \alpha(t,s)(f_t\otimes1_s)\sigma_{s,x},\qquad
 \alpha(s,t)(1_y\otimes\sigma_{s,t})(\sigma_{s,y}\otimes1_t)
                  (1_s\otimes f_t),
\]
where the group bases identify the final two lines in either order.
The maps following the scalars agree by naturality and the hexagon,
since the crossing of $s$ and $t$ is trivial in these bases.
Hence $f_t$ survives exactly for $t\in\rad\beta$, proving
\eqref{eq:rad}.

If $\rad\beta=1$ the functor is fully faithful. Source and target
have equal Frobenius--Perron dimension by \cite[Corollary~8.14]{ENO},
so it is an equivalence. Reversing products proves the assertion.
\end{proof}

For the existence question of Schaumann and Etingof
\cite[Question~2.20]{E}, the nonpivotal category of
\cite[Theorem~1.1]{LZ} already gives a negative answer on the
regular module. A matched pivot
induces a pivot on the dual \cite[Theorem~4.5]{Sch}. In \cite[Corollary~3.1]{Chen} the base is the spherical
center of a nonpivotal category $\F$ and the indicated dual is
$\F\bo\F^{\mop}$ up to tensor reversal. We can remove both of these intrinsic obstructions.

\begin{theorem}[A Morita autoequivalence admitting no matched pivot]
\label{thm:negative}
There is a fusion category $\C$ of rank $192$ with exactly two
pivots, both spherical, and an indecomposable $\C$-module category
$\M$ of rank $48$ such that $\C^*_\M\simeq_\otimes\C$ and neither
pivot is matched to $\M$.
\end{theorem}
\begin{proof}
Use the rank-$48$ category $\F$ of \cite[Theorem~1.1]{LZ}.
Take $\D=\vct$, $G=\langle p\rangle=C_2$ and $K=P$. Let
$\C=\A$ and $\M=\A_{L(K,\alpha)}$ with
\[
          \alpha(\eps^a p^b,\eps^c p^d)=(-1)^{bc}.
\]
This bicharacter is a normalized cocycle with nondegenerate
commutator. Lemma~\ref{lem:ind} gives the tensor equivalence of the
dual with $\A$. Every pivot of $\A$ restricts to the first factor,
so \eqref{eq:sign} and Lemma~\ref{lem:trace} preclude matching.
The two ranks are
$2\cdot 2\cdot48=192$ and $192/4=48$.
For this example $\univ(\T)=1$ by \cite[Proposition~5.4]{Sh}.
Thus $\A$ has exactly two pivots, both spherical. They differ on $p$,
and both give $\eps$ dimension $-1$.
\end{proof}

The sign obstruction for the canonical pivot on a sphericalization
appears in \cite[Example~3.14]{Sch} and \cite[Example~2.7(5)]{E}.
Here the anticommuting generators $\eps,p$ of the twisted algebra
ensure that the two ends are tensor equivalent. A choice of such
an equivalence makes $\M$ an invertible bimodule. Already the left
action excludes every pivot. For the obstruction to a bimodule
pivot with a specified base pivot see \cite[Proposition~3.13]{CJN}.

\subsection{Realization of arbitrary matching heights}\label{sec:sharp}
It remains to arrange a nondegenerate pairing for each of the
subgroups of Theorem~\ref{lem:blocks}. Adjoining its character group
to each subgroup achieves this without changing the quotient heights.

\begin{proof}[Proof of Theorem~\ref{thm:match}(ii)--(iii) for $f(\varnothing)=0$]
Choose $P^0=\langle\eps\rangle\times G_0$ and $K_i^0$ as in
Theorem~\ref{lem:blocks}. Use the rank-$48$ input $\F$ and the
base $\C=\A$ constructed above
with $\D=\vct$ and
\[
 D_i=\widehat{K_i^0},\qquad G=G_0\times\prod_{i\in V}D_i,
 \qquad K_i=K_i^0\times D_i .
\]
On $K_i$ use the normalized cocycle
\[
       \alpha_i((x,\chi),(y,\psi))=\chi(y).
\]
Its commutator is $\chi(y)\psi(x)^{-1}$, a nondegenerate pairing.
Lemma~\ref{lem:ind} gives the desired dual equivalences, and
the distinct stabilizers $K_i$ distinguish the modules.
For a selection $S$, the marked quotient in \eqref{eq:quot} is
\[
       \bigl(P^0/\langle K_i^0:i\in S\rangle\bigr)
                        \times\prod_{i\notin S}D_i ,
\]
with the mark in the first factor. The extra factors leave its
height unchanged. Now Theorem~\ref{lem:blocks} and
Proposition~\ref{prop:formula} give $h=f$.
\end{proof}

For the constant filtrations of Corollary~\ref{cor:filtration} we can
require all pivots on the base to be spherical.

\begin{cor}\label{cor:faces}
For any simplicial complex $\K\subseteq 2^V$ containing $\varnothing$
with $V$ finite, the modules
of Theorem~\ref{thm:match} can be chosen so that the faces are
exactly the subfamilies admitting a common matched pivot and
\emph{every} pivot on the base is spherical.
\end{cor}
\begin{proof}
Use the rank-$48$ input, set $f=0$ on faces and $f=\infty$ elsewhere.
There are no cyclic factors $Z_E$ of order greater than two. Thus
$G$ is elementary abelian of exponent dividing two. Since
$\univ(\T)=1$, every change of pivot on $\A$ is a sign character
on $G$. Apply \eqref{eq:change}.
\end{proof}

The following product construction completes the proof of
Theorem~\ref{thm:match}(ii)--(iii) for arbitrary initial height.

\begin{cor}\label{cor:intrinsic}
Every monotone $f:2^V\to\ZZ_{\ge0}\cup\{\infty\}$ on a finite set
of labels is the matching height of pairwise inequivalent
indecomposable modules over a fusion category $\C$ of height
$f(\varnothing)$, with each selected dual tensor equivalent to $\C$.
\end{cor}
\begin{proof}
Put $r=f(\varnothing)$ and choose $\D$ of height $r$ by
\cite[Theorem~B]{Sh}, using \cite{LZ} for $r=\infty$.
Replace $f(\varnothing)$ by zero to obtain $g$ and realize $g$ by
$\C_0,(\M_i^0)$ as above. Take $\C=\C_0\bo\D$ and
$\M_i=\M_i^0\bo\D$, with the regular action in the second factor.
The defining algebras are tensored with $\one$, so their bimodule
categories acquire the factor $\D$ and the stabilizers distinguishing
the modules are unchanged on the first factor.

Every pivot factors by restriction to the two tensor factors. A
matched trace restricts to $\M_i^0\bo\one$. Conversely a module
trace on $\M_i^0$ times the regular left trace on $\D$ satisfies
\eqref{eq:partial} on elementary tensors, hence on all morphisms by
linearity and additivity. Since a slope bound must hold on both
factors, $h(S)=\max\{g(S),r\}=f(S)$.
\end{proof}

\smallskip
\noindent\textbf{Sharpness of the bounds.}
For one set $E$ of size $m\ge2$, no auxiliary $p_i$ or $D_i$ are
needed. Use the untwisted algebras on the lines generated by
\eqref{eq:circuit}. Each line has nonzero projection to $W_E$,
so the coordinate calculation in Lemma~\ref{lem:straight} below
shows that its dual is tensor equivalent to the base. At finite
$r$ the base has rank $96\cdot 2^{r+m}$ for the rank-$48$ input,
within a factor $96$ of the lower bound in Theorem~\ref{prop:helly}.
Moreover $\univ(\T)=1$ for this input \cite[Proposition~5.4]{Sh},
so $d=m$ at finite $r$ and $d=m-1$ at infinite $r$. Thus both
bounds on $|S|$ in that theorem are attained.

\part{Bicategorical pivotal compatibility}\label{part:two}

\section{Pivots on semisimple bicategories}\label{sec:family}
A family of left $\C$-modules gives two ways to ask for compatible
pivots. We can choose a pivot on $\C$ and seek a module trace on
each $\M_i$. We can also keep all module functors between the
$\M_i$ and seek a pivot on the resulting bicategory. The regular
left module $\C$ relates these questions. Its corner is
$\C^{\mop}$ by right multiplication, and evaluation at $\one$
identifies $\Fun_\C(\C,\M_i)$ with $\M_i$.
Figure~\ref{fig:bicat} illustrates the role of the connecting functors.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,
          every node/.style={inner sep=2.3pt},
          functor/.style={->,semithick,shorten <=2pt,shorten >=2pt}]
\node (reg) at (0,2.46) {$\C$};
\node[above,font=\small] at (reg.north)
      {$\End_{\C}(\C)\simeq_\otimes\C^{\mop}$};
\node (a) at (-3.78,0) {$\M_i$};
\node (b) at (3.78,0) {$\M_\ell$};
\node[below,font=\small] at (a.south) {$\End_\C(\M_i)$};
\node[below,font=\small] at (b.south) {$\End_\C(\M_\ell)$};
\draw[functor] (reg) -- node[above left] {$F_m$} (a);
\draw[functor] (reg) -- node[above right] {$F_{U(m)}$} (b);
\draw[functor] (a) to[bend left=6] node[above] {$U$} (b);
\draw[functor] (b) to[bend left=6] node[below] {$U^R$} (a);
\node[font=\small] at (0,1.22) {$UF_m\simeq F_{U(m)}$};
\end{tikzpicture}
\caption{Three objects of a full module bicategory. Here
$F_m(X)=Xm$ and $U$ is a module functor. A pivot must also
compare the connecting functors with their double right adjoints.}
\label{fig:bicat}
\end{figure}

\subsection{Relative pivotal height and corner slopes}
Let $\B_S$ be the full sub-bicategory on a finite family of simple
objects $(X_i)_{i\in S}$ of a finite semisimple $2$-category.
A bicategorical pivot consists of isomorphisms $u\to u^{RR}$ with
the double right adjoint, natural in $2$-cells and compatible with
units and composition. Its object components are identities.
Equivalently, one has a pivot on the multifusion category
$\bigoplus_{i,j\in S}\Hom(X_i,X_j)$, with composition as product
and zero for noncomposable pairs, up to the choice of duality convention.

The relative pivotal height $H(S)$ is the least integer $k\ge0$ for which
a single such pivot induces a slope killed by $2^k$ in each corner
$\End(X_i)$. We take $H(\varnothing)=0$ and $\min\varnothing=\infty$.
Thus $H(\{i\})$ is the pivotal height of $\End(X_i)$. At height
zero the induced pivots are spherical in each corner. We impose no
spherical trace identity on morphisms between distinct objects.

For a simple $u:i\to j$ write $d^L(u)$ and $d^R(u)$ for the two
scalar traces at $i$ and $j$. The dimensions do not vanish. Indeed
$\one_j$ occurs once in $uu^R$ by adjunction and simplicity. The
pivotal cup and cap are nonzero and pair nontrivially through this
unique copy by semisimplicity. The same applies at $i$. This is
the nonvanishing argument in \cite[Lemma~2.1]{Chen}.

\begin{lemma}\label{lem:slopes}
For a fixed pivot, the sets of slope values on simples agree in
any two corners in the same connected component.
\end{lemma}
\begin{proof}
Write $s(u)=d^L(u)/d^R(u)$. The multiplicativity
\begin{equation}\label{eq:prod}
                 s(w)=s(v)s(u)\qquad(w\subset vu)
\end{equation}
for simple $u,v,w$ is \cite[Lemma~3.26]{P}. We recall a trace
proof. For a projector $e$ onto one copy of $w$, close $v$ towards
its source to obtain $a\,\id_u$, or $u$ towards its target to
obtain $b\,\id_v$. Nesting and cyclicity give
\[
         d^L(w)=a\,d^L(u),\qquad d^R(w)=b\,d^R(v).
\]
Closing towards the common intermediate object in both orders gives
$a\,d^R(u)=b\,d^L(v)$. Indeed one inserts the cups for $v^Rv$
and $uu^R$, applies $1_{v^R}\,e\,1_{u^R}$ and removes both pairs
by the caps. Interchange gives the two orders of evaluation. This
proves \eqref{eq:prod}.

For $u:i\to j$ simple, $s(u^R)=s(u)^{-1}$ since $\one_i\subset u^Ru$.
Given $x:i\to i$ simple, $uxu^R$ is nonzero since $u^R(uxu^R)u$
contains $x$. Every simple summand of $uxu^R$ has slope $s(x)$
by \eqref{eq:prod} twice. Reverse the roles of $i,j$ and follow a
chain of nonzero Hom categories.
\end{proof}

\subsection{Choosing a regular object}
For left $\C$-modules $(\M_i)_{i\in V}$ let $*$ be an additional
label for the regular module. Write $h$ for matching height over
$\C$ and $H$ for relative pivotal height in the module bicategory.

\begin{theorem}[Matching and relative pivotal height]\label{prop:bridge}
For every $S\subseteq V$,
\[
                       H(S\cup\{*\})=h(S).
\]
More generally, in a connected full family of simple objects one
may take any object $X$ as the regular one, with
\[
         \C=\End(X)^{\mop},\qquad \M_Y=\Hom(X,Y)
\]
and left action by precomposition.
\end{theorem}
\begin{proof}
Given a pivot on the enlarged family, restrict it to each pair
$*,i$ and reverse the tensor product of the entire two-object
multifusion category. The regular corner is now $\C$ by right
multiplication, and the block of functors from $*$ to $i$ is
$\M_i$ by evaluation at $\one$. The left trace on this block
satisfies \eqref{eq:partial} by nesting evaluations
\cite[Proposition~2.19(i)]{E}. The regular pivot is the same
for every pair. Reversal interchanges the two dimensions and
preserves the slope order. Thus $h(S)\le H(S\cup\{*\})$,
also for $S=\varnothing$ by restriction to the regular corner.

Conversely, choose a common matched pivot $j$ and one module trace
for each object, with $\tr_j^L$ on the regular module. By
\cite[Theorem~4.5, equations (4.12)--(4.14)]{Sch} the trace pairings
give natural module isomorphisms $a_F:F\to F^{LL}$ for \emph{all}
module functors between these objects. They are natural in module
transformations and multiplicative in composable functors. To use
right adjoints take
\[
           F\simeq(F^{RR})^{LL}
                \xrightarrow{\ a_{F^{RR}}^{-1}\ }F^{RR}.
\]
The first comparison is coherent by uniqueness of adjoints.

By \cite[Corollary~4.6]{Sch} the regular trace is also a module trace
for the induced endofunctor pivot in the left adjoint convention.
Apply the trace equation to right multiplication by $x$ at $\one$.
Its induced left dimension is $d_j^L(x)$, and applying the same
argument to its dual gives the other dimension. Interchanging dual
conventions can invert the slopes and preserves their order. By
Lemma~\ref{lem:slopes} this order holds in every corner. Taking the
minimum over $j$ gives $H(S\cup\{*\})\le h(S)$.

Finally, semisimple Morita theory identifies the ambient connected
component with modules over $\End(X)^{\mop}$ by $Y\mapsto\Hom(X,Y)$
\cite[Theorem~1.4.9 and Remark~2.1.22]{DR}. Restrict to the selected
objects. A biequivalence transports pivots by the canonical adjoint
comparisons and preserves scalar traces.
\end{proof}

Deleting the regular object gives only the inequality
\[
                     H(S)\le H(S\cup\{*\})=h(S).
\]
For the rank-$48$ module of Theorem~\ref{thm:negative}, the single
remaining corner is sphericalizable, whereas no pivot on the base
is matched to this module. The two heights are therefore $0$ and
$\infty$. To prove Theorem~\ref{thm:bicat} we need families for
which the matching obstruction survives deletion on every subset.

\subsection{The central character obstruction}\label{sec:central}
Return to $\A=\T\bo\D\bo\vct_G$ and $P=\langle\eps\rangle\times G$
of Section~\ref{sec:algebra}. We use the untwisted algebras
$L_K=L(K,1)$ for elementary abelian $2$-subgroups $K\le P$, and
write $\M_K=\A_{L_K}$. The aim is to recover the character of $P$
in Proposition~\ref{prop:formula} from a pivot on the selected
objects alone. The connecting functors force the character to agree
across corners. The untwisted multiplication forces it to be trivial
on the selected subgroups, and the first factor $\T$ fixes its value
on $\eps$.

For $b\in P$ write $B_b^i(m)=bm$ on $\M_{K_i}$ with right action
$1_b\otimes\rho_m$ and left module constraint
$\sigma_{b,x}\otimes1_m$. For $u:\M_{K_i}\to\M_{K_l}$ with constraint
$c_{x,m}:u(xm)\to xu(m)$ the maps $c_{b,m}$ give
\begin{equation}\label{eq:inter}
                         uB_b^i\simeq B_b^l u
\end{equation}
as module functors. Indeed the required equality
\[
 (\sigma_{b,x}\otimes1)(1_b\otimes c_{x,m})c_{b,xm}
    =(1_x\otimes c_{b,m})c_{x,bm}u(\sigma_{b,x}\otimes1)
\]
is naturality in $\sigma_{b,x}$ after applying the module constraint
axiom on both sides.

\begin{lemma}\label{lem:action}
On any nonempty subfamily carrying a pivot, $\delta(b)=d^R(B_b^i)$
is independent of $i$ and defines a character of $P$. It is trivial
on every selected $K_i$.
\end{lemma}
\begin{proof}
Any two modules are connected by a nonzero functor, for instance
tensor product over $L_{K_i}$ with the free
$(L_{K_i},L_{K_l})$-bimodule $L_{K_i}\otimes L_{K_l}$.
Choose a simple connecting functor $u$. By nesting right traces in
\eqref{eq:inter},
\[
 d^R(u)d^R(B_b^i)=d^R(uB_b^i)=d^R(B_b^l u)=d^R(B_b^l)d^R(u).
\]
Cancel $d^R(u)\ne0$. The group multiplication maps are central, so
$B_b^i B_c^i\simeq B_{bc}^i$ as module functors. This proves
multiplicativity.

Fix $K=K_i$. For $t\in K$ define
$\eta_{t,m}=\rho_{m,t}\sigma_{t,m}:tm\to m$, using the action of
the $t$-summand. On $tms$ with $s\in K$ we have
\begin{align*}
 \eta_{t,m}(1_t\otimes\rho_{m,s})
  &=\rho_{m,t}(\rho_{m,s}\otimes1_t)
      (1_m\otimes\sigma_{t,s})(\sigma_{t,m}\otimes1_s)\\
  &=\rho_{m,s}(\eta_{t,m}\otimes1_s).
\end{align*}
The first equality uses naturality and the hexagon, and the second
uses commutativity of $L_K$ in the center for our chosen lifts,
namely $\mu_{s,t}\sigma_{t,s}=\mu_{t,s}$. This checks right linearity.
The hexagon gives
$\eta_{t,xm}=(1_x\otimes\eta_{t,m})(\sigma_{t,x}\otimes1_m)$,
which checks module naturality. The maps are invertible by the
group law. Hence $B_t^i\simeq\id$ as a module functor.
\end{proof}

The choice of half-braiding enters the second equality. For example,
take $L=\one\oplus g$ in $\vct_{C_2}$ with ordinary multiplication.
If the acting lift of $g$ has $\sigma_{g,g}=-1$, its action on
$(\vct_{C_2})_L\simeq\vct$ has module constraint $-1$ at $g$ in the
usual trivialization. No invertible scalar intertwines this constraint
with the identity constraint. Likewise a nontrivial commutator in the
twisted construction prevents the preceding trivialization.

\begin{lemma}\label{lem:corner}
If $\eps\notin K$, every pivot on $\End_\A(\M_K)$ gives $B_\eps$
dimension $-1$. If $\eps\in K$, this endomorphism category admits
no pivot.
\end{lemma}
\begin{proof}
In the first case restrict $x\mapsto R_x$ of Lemma~\ref{lem:ind}
to the first factor $\T^{\mop}$. For $x,y$ in that factor only
$t=1$ contributes to \eqref{eq:rad}, since no other element of $K$
has trivial $G$-coordinate. Hence the restriction is fully faithful.
The maps $\sigma_{\eps,m}:B_\eps(m)\to R_\eps(m)$ respect the right
action by $\sigma_{\eps,L}=\sigma_{L,\eps}^{-1}$, and respect the
module constraint by the hexagon. Full faithfulness lifts the pivot
and its monoidality equations along the canonical duality comparisons.
Now \eqref{eq:sign} gives the asserted dimension.

In the second case $K=\langle\eps\rangle\times(K\cap G)$, so the
algebra and its module category split as products. The first factor
is $\T_{\one\oplus\eps}$, tensor equivalent to $\F$ by de-equivariantization
of the sphericalization \cite[\S5.3]{Sh}. Right tensor product over
$\one\oplus\eps$ embeds its tensor reverse fully faithfully into the
$\T$-module endofunctors. Indeed the component of a module
transformation at the unit determines its components on free
modules and hence on their retracts. Every map at the unit acts by
right tensoring. Taking the identity functors on
the other factors preserves full faithfulness since their identities
are simple. A corner pivot would induce a pivot on $\F^{\mop}$.
\end{proof}

\begin{prop}\label{prop:relative}
For the untwisted family $(\M_{K_i})_{i\in V}$, deletion of the
regular module preserves every height. More precisely, for
$P_S=P/\langle K_i:i\in S\rangle$ one has
\[
                   H(S)=\htwo(\bar\eps;P_S)=h(S).
\]
\end{prop}
\begin{proof}
For $S=\varnothing$ all three quantities vanish. If $\eps$ belongs to
some selected $K_i$, both heights are infinite by
Lemmas~\ref{lem:trace} and~\ref{lem:corner}, and $\bar\eps=1$.
Otherwise a pivot on the selected family gives a character of $P_S$
taking $\bar\eps$ to $-1$ by Lemmas~\ref{lem:action} and~\ref{lem:corner}.
The slope on the invertible $B_b^i$ is $\delta(b)^{-2}$. Thus if
$H(S)\le k$, we can take $\delta^{2^{k+1}}=1$. By the character test
of Proposition~\ref{prop:formula} we obtain $h(S)\le k$.
Theorem~\ref{prop:bridge} and restriction give the opposite
inequality.
\end{proof}

\section{Higher-order local-to-global obstructions}\label{sec:finish}
\subsection{Realization in connected fusion 2-categories}
From now on take $\D=\T^{\mop}$. The category
$\T\bo\T^{\mop}$ is Morita equivalent to $Z(\T)$ via the regular
bimodule $\T$. Its bimodule endofunctors are given by central objects.
Taking the product with $\vct_G$ preserves Morita equivalence.
Since $G$ is abelian, $Z(\T)\bo\vct_G$ is braided. Thus the underlying
bicategory of the connected fusion $2$-category
\[
                  \X=\operatorname{Mod}(Z(\T)\bo\vct_G)
\]
is biequivalent to the bicategory of left $\A$-modules
\cite[Construction~2.1.19 and Remark~2.1.22]{DR}. Here one can
interchange left and right modules on the braided side. We only
transport the underlying bicategory. Indecomposable modules correspond
to simple objects.

We shall use the same change of coordinates in two ways. Applied
to one subgroup it identifies a corner. Applied simultaneously to
several subgroups it compares the full sub-bicategories, including
all their connecting functors.

\begin{lemma}\label{lem:straight}
Write $G=W\times Z$, where $W$ is an elementary abelian $2$-group. Suppose the
projection $K\to W$ is injective. Then
\[
                  \End_\A(\M_K)\simeq_\otimes\A^{\mop}.
\]
\end{lemma}
\begin{proof}
Write $U$ for the image in $W$. Then $K$ is the graph of a
homomorphism $U\to\langle\eps\rangle\times Z[2]$. Extend this map
to a homomorphism $b$ on $W$ by choosing a complement.
For an object $a$ in the complementary factors and $w\in W$, put
\begin{equation}\label{eq:shear}
                  F_b(a,w)=(a b(w),w).
\end{equation}
Its tensorator moves $b(w)$ past $a'$ by the half-braiding and then
multiplies $b(w)b(w')$. The hexagon and coherent multiplication
give the pentagon. The functor is an equivalence on each homogeneous
component. On the group lines its tensorator is the canonical
identification in the group bases, so $F_b(L_K)\simeq L_U$ as algebras
since $b(w)^2=1$.

Write $\A=\A_0\bo\vct_U$ after choosing a complement to $U$.
The module category for $L_U$ is the regular $\A_0$-module with
$\vct_U$ acting by forgetting degrees. An $\A_0$-module endofunctor
is right tensoring by an object of $\A_0$. The remaining constraints
are a representation of $U$ on that object. Decomposing into character
spaces identifies the tensor category of endofunctors with
$\A_0^{\mop}\bo\Rep(U)$. Since $U\simeq\widehat U$ this is tensor
equivalent to $\A^{\mop}$. The argument works for every auxiliary factor $\D$.
\end{proof}

\subsection{Arbitrary relative pivotal height functions}
\begin{proof}[Proof of Theorem~\ref{thm:bicat}(i)]
For the given function $f$, use $G=G_0$ and the subgroups $K_i^0$
of Section~\ref{sec:real},
with untwisted multiplication. The coordinates $p_i$ distinguish
the simple objects. Proposition~\ref{prop:relative} and
Theorem~\ref{lem:blocks} give $H=f$, including infinite singleton
values. If all singleton values vanish, no $E\in\E$ is a
singleton. Each $K_i^0$ then projects injectively to the product of
all $W_E$ and all $\langle p_i\rangle$, by independence of the
projections of its generators. Lemma~\ref{lem:straight} applies.
\end{proof}

This gives another proof of Theorem~\ref{thm:match}(ii)--(iii)
when $f(\varnothing)=0$. Adjoin a
label $*$ to $V$ and prescribe $H(S)=0$ for $*\notin S$ and
$H(S)=f(S\setminus\{*\})$ otherwise. All singleton heights are zero.
Apply Theorem~\ref{thm:bicat}(i) and take $X_*$ as the regular object in
Theorem~\ref{prop:bridge}. The equivalence of the corners gives
the required equivalences of the duals.

\subsection{Locally biequivalent but globally different families}
Part~(i) gives the numerical pattern of a minimal obstruction by
prescribing a single strict increase on $V$. For part~(ii) we must
also compare the full sub-bicategories on every proper subset.

\begin{proof}[Proof of Theorem~\ref{thm:bicat}(ii)]
Take $E=V$ of size $n$ in \eqref{eq:circuit}, $G=W_E\times Z_E$,
$K_i=\langle t_{E,i}\rangle$ and the untwisted modules $\M_{K_i}$.
The lines are distinct even for $n=2$, since $q_E\ne1$. They
project injectively to $W_E$ individually. Lemma~\ref{lem:straight}
gives the corner equivalences, and Proposition~\ref{prop:relative}
and the calculation following \eqref{eq:circuit} give all the heights.

For $n\ge3$ replace $q_E$ by $1$. The resulting lines are still
distinct, and the trivial pointed character shows that the new
family has height zero. On a proper set $S$, independence of the
selected projections gives a homomorphism
$b:W_E\to\langle q_E\rangle$ taking each selected basis vector
to $1$ and the product of the basis vectors to $q_E$ if the last
label is selected. The same $F_b$ of \eqref{eq:shear} carries all
the selected algebras to those of the comparison family. Transport
of the module actions along $F_b$ gives the claimed biequivalence
on the full sub-bicategories. The homomorphism $b$ may depend
on $S$. No single choice works on $V$, since a homomorphism
trivial on all the basis vectors is trivial on their product.
\end{proof}

\subsection{Quantitative bounds}
Any one corner bounds the number of objects needed to witness a
failure of compatibility. Choosing it as regular accounts for the
additional object in the following inequalities.

\begin{cor}\label{cor:bound}
Suppose $S$ is minimal with $H(S)>k$ for $k\ge0$. For any $X$ in
$S$ put $d_X=\dim_{\FF}\Aut_\otimes(\id_{\End(X)})[2]$. Then
\[
           |S|\le d_X+2,\qquad
           |S|\le d_X+1\quad\text{if }H(S)<\infty .
\]
For the finite positive case of Theorem~\ref{thm:bicat}(ii) every corner
has rank at least $2^{r+n-1}$.
\end{cor}
\begin{proof}
If $|S|=1$ the size bounds hold. Otherwise minimality puts the
objects in one component, since relative pivotal height takes the maximum
across components. Apply Theorem~\ref{prop:bridge} with $X$
regular. The remaining $|S|-1$ modules are minimal at threshold
$k$. Apply Theorem~\ref{prop:helly}, taking $k=0$ for the rank
bound.
\end{proof}

With the rank-$48$ input the construction of Theorem~\ref{thm:bicat}(ii)
has corner rank $96^2\,2^{r+n}$ for finite $r$. Thus the ratio to
the lower bound is bounded independently of $n$ and $r$.

\part{Global obstructions}\label{part:three}
\section{Sphericality throughout a Morita class}\label{sec:test}

The Morita dual of the regular module is $\C$ itself. To test the
entire Morita class, we allow an independent spherical structure on
each $\C^*_\M$. Flexibility asks for one pivot on $\C$ matched to
\emph{all} its modules. We express the last two tests in the center
and use the difference between them to prove Theorem~\ref{thm:F}.

\subsection{\'Etale algebras in the Drinfeld center}\label{sec:etale}
We write $\C^{\rev}$ for reversal of the braiding, keeping the
tensor product. For a connected \'etale algebra $A$ in a braided
fusion category $\D$ we write $\D_A$ for the right modules and
$\D_A^0$ for the local modules. Here \'etale means commutative
and separable, and connected means $\dim\Hom(\one,A)=1$.
We impose no twist condition in this definition. A module is local
if its action is unchanged by double braiding with $A$. In a
nondegenerate category a connected \'etale algebra $L$ is Lagrangian
if $\FP(L)^2=\FP(\D)$.

The center $\D=Z(\C)$ is nondegenerate
\cite[Corollary~3.9]{DGNO}. Suppose it has a ribbon structure.
Its universal grading group $W$ is abelian. For any connected \'etale algebra $A$, the
twist on $A$ is an involutive algebra automorphism. Indeed balancing
and commutativity make it an algebra automorphism. The multiplication
pairing with values in the unit is nondegenerate
\cite[Remark~3.4]{DMNO}, so the twists of two dual constituents
are reciprocal. Ribbon duality makes them equal.

The degree and twist pairs $(\deg X,\theta_X)$ for simple
$X\subset A$ form a subgroup of $W\times\{\pm1\}$. Indeed
multiplication on any two simple subobjects $X,Y$ is nonzero.
Otherwise associativity would make the product on
$X^*\otimes X\otimes Y$ vanish for every copy of $X^*$.
Choose a copy pairing nontrivially with $X$ and restrict to the unit
summand of $X^*\otimes X$. This gives a nonzero multiple of the
inclusion of $Y$, a contradiction
\cite[proof of Corollary~8.2]{Sh}. A simple in the image of the
product realizes the sum of degrees and product of twists. The pairs
thus form a finite submonoid of a group, hence a subgroup.

Let $U:Z(\C)\to\C$ be the forgetful functor. We take
half-braidings $UX\otimes Y\to Y\otimes UX$ and write
$L_\M$ for the Lagrangian algebra of $\M$ in the convention of
\cite[Definition~4.1 and Theorem~4.5]{YS}. These algebras correspond
to indecomposable $\C$-modules, and $\D_{L_\M}$ is the Morita dual
up to tensor reversal \cite[Proposition~4.8 and Remark~4.9]{DMNO}.
Inverting the half-braidings to pass to the convention of
\cite{DMNO} reverses the braiding and preserves commutativity.
For tensor products of right $A$-modules we use the left action
$\rho_M c_{M,A}^{-1}$ as in \cite[\S7.1]{Sh}. The other choice
$\rho_M c_{A,M}$ gives the reversed tensor product via the braiding,
which does not affect sphericalizability.

\subsection{The doubled-degree criterion}
Changing the ribbon structure on $\D$ amounts to multiplying the
twist by a sign character of $W$. All these characters are trivial
on the subgroup $2W$ of doubles. Thus a negative twist on a
constituent of degree in $2W$ cannot be corrected in this way.
The single-constituent criterion \cite[Corollary~8.2]{Sh} states
that $\D_L$ is sphericalizable exactly when $L$ has no such
constituent. Equivalently there is a sign character $\eta$ of $W$
with $\eta(\deg X)=\theta_X$ for all $X\subset L$. Indeed in the
absence of such a negative constituent the subgroup of pairs in
$W/2W\times\{\pm1\}$ projects injectively to $W/2W$. Its sign
character extends from the image to this $\FF$-vector space.
The character can be chosen separately for each $L$.

\begin{theorem}[Sphericality throughout a Morita class]\label{thm:E}
Let $\C$ be a fusion category whose Drinfeld center $\D=Z(\C)$
admits a ribbon structure with twist $\theta$. Put $W=\univ(\D)$
and let $\D_{2W}$ be the full fusion subcategory on degrees in $2W$.
The following are equivalent.
\begin{enumerate}
\item Every Morita dual $\C^*_\M$ admits a spherical structure.
\item Every connected \'etale algebra $A$ in $\D_{2W}$ satisfies
$\theta_A=\id_A$.
\end{enumerate}
\end{theorem}

\begin{proof}
For a fusion subcategory $\R\subseteq\D$, write $L\cap\R$ for the
sum of the isotypic components in $\R$. It is connected \'etale
by \cite[Corollary~3.3]{DNO}. Thus (2) applied to
$L\cap\D_{2W}$ proves (1).

Conversely, every connected \'etale algebra $A$ in $\D$ is
contained in a Lagrangian algebra. Indeed $\D_A^0$ has trivial
Witt class \cite[Proposition~5.4]{DMNO}, so it is a center and
contains a Lagrangian algebra \cite[Propositions~5.8 and 4.8]{DMNO}.
Lifting this algebra over $A$ gives the desired $L$ by
\cite[Proposition~3.16 and Corollary~3.32]{DMNO}. Explicitly,
the dimension of the lift is multiplied by $\FP(A)$
\cite[proof of Lemma~3.5]{DNO}, and
$\FP(\D_A^0)=\FP(\D)/\FP(A)^2$. If $A$ lies in $\D_{2W}$,
(1) applied to this $L$ makes the twist trivial on $A$.
\end{proof}

\subsection{Matching and internal endomorphism algebras}
The dimension matrix \eqref{eq:matrix} gives two useful tests.
For every simple $m\in\M$,
\begin{equation}\label{eq:internal}
      j\text{ is matched to }\M
               \quad\Longleftrightarrow\quad d^L_j([m,m])\ne0 .
\end{equation}
Indeed $Q$ is zero in the unmatched case and has no zero entries
in the matched case. For a connected separable algebra $A$ in $\C$
the regular module $m=A$ in $\C_A$ is simple, and $[m,m]=A$ by
free module adjunction. Hence matching can be tested in the base.

For the corresponding test in the center, apply
\cite[Corollary~3.15]{Shi} to the identity
module functor. This gives $UL_\M\simeq\int_{m\in\M}[m,m]$
(see also \cite[after (4.5)]{YS}). For $V\in\C$ we obtain
\[
 \Hom_\C(V,UL_\M)\simeq
 \operatorname{Nat}(V\otimes-,\id_\M)
 \simeq\bigoplus_{m\in\Irr(\M)}\Hom_\M(Vm,m).
\]
The transformations here are ordinary linear natural transformations.
The second isomorphism follows by semisimplicity. Thus $UL_\M$
is the direct sum of the $[m,m]$, one per simple class. In particular,
\begin{equation}\label{eq:Lmatch}
 d^L_j(UL_\M)=\operatorname{Tr}Q
   =\begin{cases}
        \dim(\C)&\text{if $j$ is matched to $\M$},\\
        0&\text{otherwise}.
     \end{cases}
\end{equation}
This identity is insensitive to interchanging left and right
dimensions, since that transposes $Q$.

\subsection{Simultaneous matching from degrees and twists}\label{sec:twists}
Fix a spherical pivot $j_0$ on $\C$. Give $Z(\C)$ the induced
ribbon structure with twist $\theta$, so that $U$ preserves pivotal
traces \cite[\S1J]{BV}. Put $G=\univ(\C)_{\ab}=\widehat A$,
now written additively, where $A=\Aut_\otimes(\id_\C)$.
For a simple $X$ in $Z(\C)$, the object $UX$ is homogeneous in $G$.
Indeed, for $\chi\in\widehat G$ and half-braiding $c_{X,Y}$,
naturality and monoidality of $\chi$ give
\[
 c_{X,Y}(\chi_{UX}\otimes\chi_Y)=(\chi_Y\otimes\chi_{UX})c_{X,Y}.
\]
Cancel $\chi_Y$ by naturality of the half-braiding. Thus $\chi_{UX}$
is a central endomorphism of $X$, hence scalar. Characters separate
the degrees in $G$ (cf.\ \cite[proof of Proposition~8.1]{Sh}).
Denote the common degree by $g_X$.

\begin{theorem}[Simultaneous matching in the center]\label{thm:twists}
Let $j_0$ be a spherical pivot on $\C$ and let $L_i\in Z(\C)$
be the Lagrangian algebras of the modules $\M_i$. For
$\chi\in\widehat G$, the pivot $j_0\chi$ is matched to every
$\M_i$ for $i\in S$ if and only if
\begin{equation}\label{eq:centraltest}
          \chi(g_X)=\theta_X\qquad(X\subset L_i,\ i\in S).
\end{equation}
The sets $\Gamma_i=\{(g_X,\theta_X):X\subset L_i\}$ are subgroups
of $G\times\{\pm1\}$. With $\eps=(0,-1)$ one has
\[
 h(S)=\htwo\Bigl(\bar\eps;(G\times\{\pm1\})/
                                  \sum_{i\in S}\Gamma_i\Bigr).
\]
In particular, $h(S)>k$ if and only if one can choose a simple
$X_i\subset L_i$ for each $i\in S$ such that
\begin{equation}\label{eq:witness}
            \sum_{i\in S}g_{X_i}\in 2^{k+1}G,\qquad
            \prod_{i\in S}\theta_{X_i}=-1 .
\end{equation}
Moreover, $h(S)=\infty$ if and only if one can make the sum zero
and the product $-1$.
\end{theorem}
\begin{proof}
On $L_i$ let $u$ act by $\chi(g_X)^{-1}$ on each simple summand $X$.
Degrees add under tensor product, so $u$ is an algebra automorphism.
Write $J_0$ for the induced spherical pivot in the center and
$m_X$ for the multiplicity of $X$ in $L_i$. Then
\[
 d^L_{j_0\chi}(UL_i)=\sum_{X\in\Irr(Z(\C))}
 m_X\chi(g_X)^{-1}d^L_{j_0}(UX)=\tr_{J_0}(u).
\]
Here $U$ preserves the reference trace. The pivot $j_0\chi$ need not be spherical. Since $L_i$ is connected \'etale in the ribbon center,
\cite[Lemma~7.1]{Sh} identifies nonvanishing with
$\theta_{L_i}u=\id_{L_i}$. Thus \eqref{eq:Lmatch} gives
\eqref{eq:centraltest}.

Since degrees add under tensor products, the multiplication argument
of Section~\ref{sec:etale} shows that $\Gamma_i$ is a subgroup.
The characters detecting $\eps$ are $(g,t)\mapsto\chi(g)t^{-1}$.
Triviality on $\Gamma_i$ is exactly \eqref{eq:centraltest} for $i$.
Since $s_{j_0\chi}=\chi^{-2}$, \eqref{eq:character} gives the height
formula. The mark is divisible by $2^{k+1}$ in the quotient precisely
when $\sum_{i\in S}\Gamma_i$ meets $2^{k+1}G\times\{-1\}$.
This gives \eqref{eq:witness}, allowing $X_i=\one$. Infinite height
means that the mark itself belongs to the sum.
\end{proof}

If $\M_i$ admits a matched pivot $j_0\chi_i$, then $\Gamma_i$
is precisely \eqref{eq:matchinggraph}. Indeed \eqref{eq:centraltest}
makes it the graph of $\chi_i$ on its projection to $G$, and the
annihilator of the projection is $B_i$ by Lemma~\ref{lem:coset}.
Otherwise $\eps\in\Gamma_i$.

For a prescribed pivot, compare the symmetric Frobenius criterion
\cite[Propositions~4.8 and 4.10]{YS} and the trivial-twist test
\cite[Lemma~2.6]{SY}. The dual is fusion, hence unimodular.
By \cite[Definition~A.6 and Proposition~A.10]{E} a module trace
is then equivalent in existence to a trivialization of the relative
Serre functor. The left and right versions are inverse after
untwisting by the pivot \cite[Appendix, (5)--(6)]{E}. The proof
above uses only the reference ribbon structure and the trace
identity \eqref{eq:Lmatch}.

\smallskip
\noindent\textbf{Modular bases.}
For a modular category $\B$ with ribbon pivot $j_0$, put
$P=\univ(\B)$. Under $Z(\B)\simeq\B\bo\B^{\rev}$ the two central
embeddings both forget to the identity. Thus the induced pivot
restricts to $j_0$ on both factors and the second twist is inverted.
For $X=Y\bo Z$ with degrees $(a,b)$, $UX=Y\otimes Z$ has degree
$a+b$. Hence the equations for $L_i$ are
\begin{equation}\label{eq:chitest}
       \chi(a+b)=\theta_X=\theta_Y\theta_Z^{-1}
                         \qquad(X=Y\bo Z\subset L_i),
\end{equation}
where the two twists on the right are taken in $\B$. For one module
the obstruction at threshold $k$ is a single constituent of negative
twist with $a+b\in 2^{k+1}P$.

\subsection{Computation from the module action}
There is a second way to obtain the subgroups. It works without a
spherical structure and avoids constructing the center.

\begin{prop}[Computing matching subgroups from module action matrices]
\label{prop:compute}
Fix a pivot $j_0$ and use $\widetilde P$, $\eps$ and $\widetilde K_i$
from the proof of Theorem~\ref{thm:representation}. Write
$G=\univ(\C)_{\ab}=\widehat A$ multiplicatively. For any one simple
$m\in\M_i$, set
\[
 w_m(\gamma)=\sum_{\substack{X\in\Irr(\C)\\\deg X=\gamma}}
      N_{Xm}^m\,d^L_{j_0}(X),\qquad (\deg X)(a)=a_X\quad(a\in A).
\]
The matching set is empty exactly when $w_m(1)=0$, in which case
$w_m$ vanishes identically and $\widetilde K_i=\langle\eps\rangle$.
Otherwise
\[
 \widetilde K_i=\{(\gamma,w_m(\gamma)/w_m(1)):
                                w_m(\gamma)\ne0\}.
\]
In particular the subgroup is independent of the choice of $m$.
\end{prop}
\begin{proof}
For $a\in A$ the left dimension changes by the inverse scalar, so
\[
 \widehat w_m(a)=\sum_{\gamma\in G} w_m(\gamma)\gamma(a)^{-1}
                =d^L_{j_0a}([m,m]).
\]
By \eqref{eq:internal} its support is
$\{a:j_0a\in\Piv_{\M_i}(\C)\}$. Empty support gives $w_m=0$.
Otherwise the support is $a_iB_i$ and the transform is constant
there, since \eqref{eq:ratio} with $n=m$ gives $b_X=1$ for every
$b\in B_i$ whenever $N_{Xm}^m\ne0$. Fourier inversion gives
\[
 w_m(\gamma)=\frac{1}{|A|}\sum_{a\in a_iB_i}\widehat w_m(a_i)\gamma(a)
   =\frac{|B_i|}{|A|}\widehat w_m(a_i)\gamma(a_i)
                                    \mathbf 1_{B_i^\perp}(\gamma).
\]
Taking $\gamma=1$ and using \eqref{eq:matchinggraph} proves the formula.
\end{proof}

Consequently all matching heights of a finite family can be computed
from the action matrices, the pivotal dimensions for one pivot and
the universal abelian grading of the base, without enumerating
pivotal structures. We spell out how to retain the mark in a Smith
normal form calculation.

Choose cyclic generators $\gamma_\ell$ of $G$ of orders $n_\ell$
in a direct sum decomposition. Take $u_\ell^2=\gamma_\ell(s_{j_0})$,
where $s_{j_0}(X)=d^L_{j_0}(X)/d^R_{j_0}(X)$. In additive notation
$\widetilde P$ has generators $\eps,x_\ell=(\gamma_\ell,u_\ell)$
and relations
\[
     2\eps=0,\qquad n_\ell x_\ell=b_\ell\eps,\qquad
     (-1)^{b_\ell}=u_\ell^{n_\ell},\quad b_\ell\in\{0,1\}.
\]
Indeed these generators surject onto $G$ and contain the kernel,
and the relations give at most $2|G|$ elements. To kill a pair
$(\prod_\ell\gamma_\ell^{c_\ell},t)$ in a selected subgroup, append
the relation $\sum_\ell c_\ell x_\ell+e\eps=0$, where
$(-1)^e=t\prod_\ell u_\ell^{-c_\ell}$. Use the full group before
$2$-primary projection, as permitted by \eqref{eq:character}.

Reduce this presentation to Smith normal form, applying the generator
change to $\eps$ as well. If the mark becomes zero then $h(S)=\infty$.
Otherwise its nonzero coordinates in cyclic factors of orders $d_\ell$
are $d_\ell/2$, and
\[
       h(S)=\min_{\ell:\bar\eps_\ell\ne0}
                          \bigl(\nu_2(d_\ell)-1\bigr).
\]
For example, in $\cyc{2}\times\cyc{8}$ the marks $(1,0)$ and $(0,4)$
have heights zero and two. The invariant factors alone therefore
do not determine the answer.

\section{A modular category without a flexible pivot}\label{sec:global}
\subsection{Construction strategy}
Put
$t=\exp(2\pi\sqrt{-1}/16)$ and choose $\gamma\in\Aut(\CC)$
with $\gamma(t)=t^3$. Let $\mathcal S$ be the Wess--Zumino--Witten
category of $\mathfrak{sp}_6$ at level $4$ with its positive
spherical structure. As in \cite[\S3]{LZ}, let $J$ be its nontrivial
invertible simple. It generates a Tannakian subcategory with regular
algebra $T=\one\oplus J$. Put $\E=\mathcal S_T^0$ and take
\begin{equation}\label{eq:base}
       \B=\E^\gamma\bo\E^{\rev}\bo\mathcal H,\qquad
       \mathcal H=Z(\vct_{C_8}).
\end{equation}
Here $C_8=\ZZ/8\ZZ$. We use the product ribbon pivot $j_0$,
transporting the positive pivot by $\gamma$ on the first factor
and taking positive pivots on the other two. The lines in
$\mathcal H$ form $P=C_8\times C_8$ under the standard pairing.
Their associator is trivial in these bases. For an invertible simple (a line), write
$q$ for its scalar self-braiding. For the positive pivot this is
its twist, and in $\mathcal H$ we have $q(a,b)=t^{2ab}$.

\begin{center}
\begin{tabular}{@{}lp{.72\linewidth}@{}}
\toprule
Factor & Role in the construction\\
\midrule
$\E^\gamma$ & Conjugation sends the dimension $\sqrt2$ of a local
Ising spin to $-\sqrt2$.\\
$\E^{\rev}$ & Pairing the two spins and passing to local modules
produces an invertible object of dimension $-1$.\\
$\mathcal H$ & Characters of $P$ change the pivot and impose
incompatible matching conditions on two modules.\\
\bottomrule
\end{tabular}
\end{center}

We first control all Morita duals by checking the twist in the
doubled degrees of $Z(\B)$. For individual matching, the same
calculation on a different subgroup gives a character of order
dividing four for each module. Finally we exhibit two modules
whose conditions on this character contradict one another.

\subsection{Controlling all Morita duals}\label{sec:sympl}
Set $\mathcal V=\E\bo\E^{\rev}$. Regrouping the factors gives
\[
  Z(\B)\simeq\B\bo\B^{\rev}\simeq
      \mathcal V^\gamma\bo\mathcal V\bo
      (\mathcal H\bo\mathcal H^{\rev})
\]
by nondegeneracy \cite[Proposition~3.7]{DGNO}. In the last factor
the twists on doubles are signs. Our task is to compare the two
copies of $\mathcal V$ after taking local modules and allowing an
additional pointed factor with twists in $\{1,-1\}$.

\subsubsection*{One symplectic factor}
\begin{lemma}\label{lem:Esimple}
The category $\E$ has rank $14$ and no proper nontrivial fusion
subcategory. Its universal grading group is trivial. For every nonunit simple of dimension $d$,
\[
                             |\gamma(d)|<d .
\]
\end{lemma}
\begin{proof}
Appendix~\ref{app:sympl} gives the rank and the dimensions as
polynomials in $u=t+t^{-1}$. Each nonunit dimension has degree
four over $\mathbb Q$.
Indeed $\mathbb Q(u)$ is cyclic of degree four with generator
$\gamma$ on this field. Its unique quadratic subfield is
$\mathbb Q(u^2)$, and all the displayed nonunit dimensions have
nonzero odd part in the power basis. Hence $\gamma(d)\ne\pm d$.
It is real and is an eigenvalue of the integral fusion matrix
having Perron root $d$. This proves the strict inequality.

Every symmetric fusion subcategory is integral
\cite[Corollary~2.46]{DGNO}, so the symmetric center of any fusion
subcategory of $\E$ is trivial. A proper nontrivial one would
therefore give a factorization into two nontrivial categories
\cite[Theorem~3.13]{DGNO}. Their ranks multiply to $14$.
A rank-two factor has nonunit dimension satisfying $d^2=1+nd$
for some integer $n\ge0$, contrary to degree four.
The adjoint subcategory is nontrivial and hence equals $\E$,
so $\univ(\E)=1$.
\end{proof}

For a positive spherical structure every connected \'etale algebra
has trivial twist by \cite[Lemma~7.1]{Sh}. This remains true after
Galois conjugating both the category and the structure, since one
can conjugate the algebra back. We use the inherited twist on local
modules over such an algebra. It is the twist of the underlying
object, and the dimension is divided by the dimension of the algebra
\cite[Theorems~1.17--1.18]{KO}, \cite[(7.2)]{Sh}. These rules
also apply with degenerate braiding. For example, in the positive
case one can embed the category into its center using the braiding.
The embedding preserves the given ribbon structure, and the local
modules whose underlying objects lie in the image form a full
ribbon subcategory.

\begin{lemma}\label{lem:Elocal}
For every nontrivial connected \'etale algebra $A$ in $\E$,
the local category $\E_A^0$ is Ising with positive spin dimension
$\sqrt2$ and spin twist $t^5$.
\end{lemma}
\begin{proof}
Let $Y$ be the simple in the row $310$ and put $d=\FP(Y)$.
Appendix~\ref{app:sympl} gives $A=\one\oplus mY$ as an object, $m\ge1$.
Summing the squares there gives $\FP(\E)=4(1+d)^2$.
Thus
\[
                  \FP(\E_A^0)=\frac{4(1+d)^2}{(1+md)^2}.
\]
For $m=2$ this lies strictly between $1$ and $2$, since $d>2$.
For $m\ge3$ it is less than $1$. Hence $m=1$.

The conformal embedding of \cite[\S4.1 and Lemma~4.1]{LZ} gives one
such algebra with Ising local modules of spin twist $t^5$. Its
normalized Gauss sum is $t^5$ since the two invertible contributions
cancel. Thus $\E$ has multiplicative central charge $t^5$.
Indeed all these positive local categories have the same charge as $\E$ by
\cite[Proposition~5.4 and Lemma~5.27]{DMNO}.
A pointed modular category of dimension four has twists of order
dividing eight, so its normalized Gauss sum belongs to
$\mathbb Q(t^2)$ and cannot equal $t^5$.

A noninvertible simple has squared dimension at least two. Thus
in dimension four there is at most one. If the unit were the only
invertible, the remaining dimension $\sqrt3$ would contradict the
rank-two fusion rule. Hence the simple dimensions are $1,1,\sqrt2$,
giving the Ising rules. The nontrivial invertible has twist $-1$
by nondegeneracy and balancing with the spin object. The normalized
Gauss sum is then the spin twist. These data determine the positive
Ising category up to braided equivalence by
\cite[Proposition~B.20 and Corollary~B.21]{DGNO}.
\end{proof}

\subsubsection*{Two opposite factors}
We use the classification of Davydov, Nikshych and Ostrik \cite[Corollary~3.3 and Theorem~3.6]{DNO}. For a
connected \'etale algebra $A$ in $\C_1\bo\C_2$, let $A_i$ be its
intersections with the factors. These are connected \'etale.
In $(\C_1)_{A_1}^0\bo(\C_2)_{A_2}^0$ the algebra over
$A_1\bo A_2$ is a graph algebra
\begin{equation}\label{eq:graph}
                   \bigoplus_{V\in\Irr(\mathcal G)}
                         V^*\bo\varphi(V),
\end{equation}
where $\mathcal G$ is a fusion subcategory of $(\C_1)_{A_1}^0$
and $\varphi$ is a braid-reversing equivalence onto a fusion
subcategory of $(\C_2)_{A_2}^0$. Taking local modules in stages
gives the local category for $A$. This description also applies
to degenerate braided factors. We will use it twice before comparing
the Galois conjugate with the positive category.

Write $\mathcal I$ for the positive Ising category of spin twist $t^5$.
\begin{lemma}\label{lem:pairs}
For any connected \'etale algebra $A$ in $\mathcal V$, the positive
local category $\mathcal V_A^0$ has one of the following forms.
\begin{enumerate}
\item It is a product of two factors obtained from $\E\bo\E^{\rev}$
by replacing either, both or neither of the copies of $\E$ by
$\mathcal I$, retaining the indicated braidings.
\item It is pointed with twists in $\{1,-1\}$, possibly $\vct$.
\end{enumerate}
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:Elocal} the first two intersections give precisely
the options in (1) before forming the graph. If the graph is trivial
we are done. If one of the factors is still $\E$ up to reversal,
Lemma~\ref{lem:Esimple} forces a nontrivial graph to identify both
whole factors. The same conclusion holds for a graph on the whole
Ising category. In either case the graph is Lagrangian by
\cite[Lemma~3.5]{DNO} and the local category is $\vct$.

The remaining graph pairs the two pointed Ising subcategories.
Write $\psi_i$ and $\sigma_i$ for their nontrivial invertibles and
the spin objects of the two Ising factors. The algebra is
$\one\oplus(\psi_1\bo\psi_2)$. The four invertibles give two free
orbits. The fixed point $\sigma_1\bo\sigma_2$ splits into two simple
local modules of dimension one, by the same adjunction calculation
as for $T$ in Appendix~\ref{app:sympl}. Their twist is $t^5t^{-5}=1$. The free orbits have
twists $1$ and $-1$. These four objects exhaust the local category,
whose dimension is $16/4=4$.
\end{proof}

\subsubsection*{Adding a pointed category}
Let $\R$ be a braided pointed fusion category with its positive
spherical structure, and suppose that all its twists are $1$ or
$-1$. It may be degenerate. Set $\mathcal Y=\mathcal V\bo\R$.

\begin{lemma}\label{lem:rightspin}
For any connected \'etale algebra $A$ in $\mathcal Y$, a simple
local module of Frobenius--Perron dimension $\sqrt2$ has twist
$t^e$ with $e$ even or $e\equiv\pm5\pmod8$.
\end{lemma}
\begin{proof}
Apply \eqref{eq:graph} to $\mathcal V$ and $\R$. The local category
on the pointed side is still pointed with twists in $\{1,-1\}$.
Indeed a pointed simple tensored with the algebra gives an invertible
free module, every simple module occurs in this way, and local
modules inherit the twist. Consequently the graph pairs only
invertibles.

Apply Lemma~\ref{lem:pairs} to the first side. Each remaining
$\E$ factor, with either braiding, has no nontrivial invertibles.
The graph algebra has the unit on that factor in every
summand, so this factor splits off unchanged from the local
category. A nonunit simple $x$ of $\E$ has $\FP(x)>\sqrt2$,
since $xx^*$ contains the unit and at least one noninvertible
summand. Thus the simple in question is the unit on each such factor.

It remains to inspect the underlying constituents before the last
local module construction. There are at most two Ising factors with
opposite braidings, together with pointed factors of twists $\pm1$.
With just one spin entry the exponent is $\pm5$ modulo $8$.
With zero or two spin entries it is even. The inherited twist gives
the result.
\end{proof}

\subsubsection*{Comparing the two ribbon structures}
Put $\mathcal U=\mathcal V^\gamma$ with the Galois transport of
the positive ribbon structure, and keep the positive one on
$\mathcal Y$. The following assertion will be used for two different choices of $\R$.

\begin{prop}\label{prop:even}
Every connected \'etale algebra in $\mathcal U\bo\mathcal Y$ has
trivial twist.
\end{prop}
\begin{proof}
Let $A_1,A_2$ be the factor intersections of such an algebra.
The second has trivial twist by positivity and the first by applying
$\gamma$ to the positive case. In the local product we have the
graph \eqref{eq:graph}, now with the first subcategory lying in
$\mathcal U_{A_1}^0$. It suffices to show that each graph summand
has trivial twist, since this twist is inherited from the original
product.

Write $V$ for a simple in this subcategory and $V'=\varphi(V)$.
The second side has positive dimensions. Transport its positive
ribbon structure, with braiding and twist reversed, to the first
subcategory. The transported and the inherited ribbon pivots differ
by a sign character. Thus
\begin{equation}\label{eq:paired}
   d(V)=\pm\FP(V),\qquad
   \theta_V\theta_{V'}=d(V)/\FP(V).
\end{equation}
In fact the transported dimension is $\FP(V')=\FP(V)$ and the
transported twist is $\theta_{V'}^{-1}$. Ribbon duality gives
$\theta_{V^*}=\theta_V$, so the second expression is the twist of
the summand in \eqref{eq:graph}.

Apply Lemma~\ref{lem:pairs} before Galois conjugation on the first
side. Local module formation commutes with conjugation, and the
fusion rules, hence the Frobenius--Perron dimensions, do not change.
By Lemma~\ref{lem:Esimple} a nonunit entry in a surviving
$\E^\gamma$ factor would give $|d(V)|<\FP(V)$, since the other
entries have absolute dimension at most their Frobenius--Perron
dimension. This contradicts \eqref{eq:paired}.

The pointed alternative in Lemma~\ref{lem:pairs} has dimensions
one. In the other alternatives $\gamma(\sqrt2)=-\sqrt2$, so a
negative sign in \eqref{eq:paired} requires exactly one spin among
at most two Ising entries. In particular $\FP(V')=\FP(V)=\sqrt2$
and
\[
                  \theta_V=t^{a},\qquad a\equiv\pm15\pmod8.
\]
The negative sign requires $\theta_V\theta_{V'}=-1=t^8$.
The exponent of $\theta_{V'}$ would therefore be $\pm1$ modulo
$8$, contrary to Lemma~\ref{lem:rightspin}. Only the positive
sign is possible.
\end{proof}

\begin{prop}\label{prop:all}
For every indecomposable $\B$-module category $\M$, the fusion
category $\B^*_\M$ admits a spherical structure.
\end{prop}
\begin{proof}
Use the product ribbon structure on the center. The universal
grading of $\E$ is trivial by Lemma~\ref{lem:Esimple}, also after
reversal or conjugation. Universal grading groups multiply under
Deligne products by their defining relations. Thus $W=\univ(Z(\B))=P\times P$.
In the last factor the objects of degree in $2W$ form a pointed
subcategory $\R$ with twists $\pm1$, since $q(2a,2b)=t^{8ab}$.
Thus $Z(\B)_{2W}$ is exactly the product of
Proposition~\ref{prop:even}. Apply Theorem~\ref{thm:E}.
\end{proof}

\subsection{Individual matching and its sharp bound}
We next determine how far the pivot on $\B$ must vary to match
each module separately. The local calculation of Lin and Zheng
\cite[\S4.2]{LZ} gives the line that detects sharpness and leads
to the incompatible modules. Its inherited twist differs from its
self-braiding.

\begin{lemma}\label{lem:lift}
In $\E^\gamma\bo\E^{\rev}$ there is a connected \'etale algebra
$D$ of trivial twist whose local category is pointed cyclic of order
four. On a generator $x$ of the local category,
\[
                 q(x)=t^2,\qquad \theta_x=t^{10},\qquad d(x)=-1
\]
for the inherited ribbon structure, with $q$ the self-braiding.
\end{lemma}
\begin{proof}
Use the conformal algebra of \cite[Lemma~4.1]{LZ} in each factor
with the indicated conjugation and reversal. Their local product is
$\mathcal I^\gamma\bo\mathcal I^{\rev}$. Lift the algebra
$\one\oplus(\psi^\gamma\bo\psi)$ over the two conformal algebras
to obtain $D$ by \cite[Proposition~3.16]{DMNO}. All these algebras
have trivial twist. As in \cite[(5)]{LZ}, the two spin entries
together form a fixed point, which splits into two simple local
modules, each with underlying object $\sigma^\gamma\bo\sigma$ at
this last step. Either one has dimension $(-\sqrt2)\sqrt2/2=-1$
and twist $t^{15}t^{-5}=t^{10}$. The other two simples come from
the free orbits of invertibles and have dimension one.

For the positive pivot on this pointed category the twist of either
split simple is $-t^{10}=t^2$, since the change of pivot negates
its dimension. This twist is its self-braiding. As $q(x)^4=-1$,
$x$ cannot have order two and hence generates the group of order
four.
\end{proof}

\Needspace{8\baselineskip}
\begin{prop}\label{prop:one}
For $\B$ as in \eqref{eq:base} we have
\[
             \max_{\M} h(\{\M\})=1,
\]
where $\M$ ranges over the indecomposable $\B$-module categories.
In particular, each $\M$ admits a matched pivot of slope order
at most two, and this bound is attained.
\end{prop}

\begin{proof}
Here $\univ(\B)=P$ since $\univ(\E)=1$. By
Theorem~\ref{thm:twists} and \eqref{eq:chitest}, to show
$h(\{\M\})\le1$ it suffices to rule out constituents of
$L=L_\M$ of twist $-1$ in the degrees
\[
             R_4=\{(a,b)\in P\times P:a+b\in4P\}.
\]
On the pointed subcategory of these degrees the twist $q(a)/q(b)$
is a sign, since $b\equiv-a\bmod 4P$. The intersection of $L$
with the full subcategory of degrees in $R_4$ is connected \'etale
by \cite[Corollary~3.3]{DNO}. Proposition~\ref{prop:even}, with this
pointed category in place of $\R$, makes its twist trivial.

For sharpness, use the copy of $\E^\gamma$ from $\B$ and the copy
of $\E$ from $\B^{\rev}$ in the center. Repeat
Lemma~\ref{lem:lift} with these two factors, leaving the rest
unchanged. The second spin now has twist $t^5$. Thus a split line
$y$ in the resulting pointed category of dimension four has
\[
              d(y)=-1,\qquad \theta_y=t^{15+5}=t^4,\qquad
              q(y)=t^{12}.
\]
In $\mathcal H\bo\mathcal H^{\rev}$ take $a=(1,2)$ and $b=(-1,0)$.
Then $q(a)/q(b)=t^4$. The line $y\bo a\bo b$ has order eight,
self-braiding one and twist $-1$. Its quadratic form is trivial
on the whole cyclic subgroup, since $q(g^k)=q(g)^{k^2}$ for a line
$g$. By \cite[Proposition~2.41]{DGNO} this subgroup has a connected
\'etale regular algebra. Lift it over the intermediate algebra
of trivial twist by \cite[Proposition~3.16]{DMNO}. Extend the lift
to a Lagrangian algebra $L$ by the proof of Theorem~\ref{thm:E}.
The summands underlying the generator retain twist $-1$ and
degree $(a,b)$, since the intermediate algebra is in pointed
degree zero. Since $a+b=(0,2)\in2P$, these summands witness
\eqref{eq:witness} at $k=0$. The module corresponding to this
$L$ therefore has matching height exactly one.
\end{proof}

\Needspace{16\baselineskip}
\subsection{Incompatible modules and failure of planar pivotality}
Individual matching permits the character to depend on the module.
For two modules this freedom already matters. Put $p=(1,-1)\in P$
and $\chi_1(a,b)=(-1)^a$. The two modules we construct satisfy the following conditions.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
Module & Condition on $j_0\chi$ & $j_0$ matched & $j_0\chi_1$ matched\\
\midrule
$\M_+$ & $\chi=1$ & Yes & No\\
$\M_-$ & $\chi(p)=-1$ & No & Yes\\
\bottomrule
\end{tabular}
\end{center}
\begin{prop}\label{prop:noflex}
There are indecomposable $\B$-module categories $\M_+,\M_-$
whose sets of matched pivots are
\[
      \Piv_{\M_+}(\B)=\{j_0\},\qquad
      \Piv_{\M_-}(\B)=\{j_0\chi:\chi\in\widehat P,\ \chi(p)=-1\}.
\]
These sets are disjoint and each contains a spherical pivot.
\end{prop}
\begin{proof}
For $\M_+$ take modules over the ordinary group algebra of all lines of
$\mathcal H$, viewed as an algebra in $\B$. It is connected and
separable. Every line fixes the simple regular module, so a matched
pivot has left and right dimension one on each line by \eqref{eq:partial}. The other two factors have trivial universal grading.
Thus only $j_0$ can be matched to $\M_+$. It is matched to
the first module by \eqref{eq:internal}, since the group algebra
has dimension $64$.

Now take local modules over $D\bo\one$ in $\B$, obtaining the
pointed category of Lemma~\ref{lem:lift} tensored with $\mathcal H$.
The line $x\bo p$ has order eight and
self-braiding $t^2t^{-2}=1$. Its cyclic subgroup is isotropic,
since the quadratic form on the $k$th power is the $k^2$th
power of this scalar. The classification of braided pointed
categories \cite[Proposition~2.41]{DGNO} therefore gives a
connected \'etale algebra
\[
                  \overline A=\bigoplus_{k=0}^7 x^k\bo (kp) .
\]
Lift $\overline A$ over $D\bo\one$ to a connected \'etale algebra
$A$ in $\B$ and take $\M_-=\B_A$. The $k$th summand has inherited
dimension $(-1)^k$ and its underlying object has pointed degree
$kp$. By the dimension formula for local modules, the change of
pivot gives
\[
 d^L_{j_0\chi}(A)=d_{j_0}(D\bo\one)
              \sum_{k=0}^7(-\chi(p)^{-1})^k.
\]
The first factor is nonzero by \cite[Lemma~7.1]{Sh}. Since
$\chi(p)^8=1$, the sum is eight if $\chi(p)=-1$ and zero otherwise.
By \eqref{eq:internal} this gives exactly the second row of the
table. The pivot $j_0\chi_1$ is spherical and matched to $\M_-$.
Both simple regular modules generate their respective categories,
so these are indecomposable.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:F}]
Take $\X=\operatorname{Mod}(\B)$ for \eqref{eq:base}. This is a
connected fusion $2$-category by \cite[Construction~2.1.19]{DR}.
Its simple objects are the indecomposable modules, with endomorphism
categories the Morita duals up to tensor reversal. Hence
Proposition~\ref{prop:all} proves (i). Proposition~\ref{prop:one}
proves (ii), including sharpness, and Proposition~\ref{prop:noflex}
proves (iii).

A planar pivotal structure in the sense of
\cite[Definition~2.2.1]{DR} induces the bicategorical comparisons
of Section~\ref{sec:family}. Indeed functoriality of the adjunctions
gives compatibility with composition, and equality of mates gives
naturality of the double-adjoint identification. Restrict to the
regular module and the two modules of Proposition~\ref{prop:noflex}.
By Theorem~\ref{prop:bridge} a common matched pivot would exist,
contrary to the two conditions in the table. This proves (iv).
\end{proof}

\Needspace{12\baselineskip}
\section{Global obstructions of arbitrary order}\label{sec:orders}
In Theorem~\ref{thm:F} the regular module and two other objects
already witness the obstruction. We now increase the number of
objects needed to witness a failure within a selected family.
As in Theorem~\ref{thm:bicat}(ii), we compare the family with
one of relative pivotal height zero. This time we control every
simple object in the completion, while allowing the endomorphism
categories to vary up to tensor equivalence.

\begin{theorem}[Global obstructions of arbitrary order]\label{thm:large}
For each $n\ge3$ there is a connected fusion $2$-category in which
every simple object has a sphericalizable endomorphism category
and there are two families, each consisting of $n$ pairwise
inequivalent simple objects indexed by $V$, with
\[
  H(V)=\infty,\qquad H'(V)=0.
\]
On each proper subset the full sub-bicategories of the two families
are biequivalent by a label-preserving biequivalence. In particular
$H(S)=0$ for every proper $S\subset V$. One can take the ambient
category to be $\operatorname{Mod}(\C)$ with $\C$ modular and
$h=H$, $h'=H'$ on all subsets of the respective lists.
\end{theorem}

\begin{proof}
Set $m=n-2$. Let $\PP$ be the positive pointed modular category
on $C_4$ with generator $s$ and $q(s)=t^{-2}$. The associated
pairing is nondegenerate since $t^{-4}$ has order four. Let
$\PP'$ be another copy with generator $s'$. Put
\[
   \R=\E^\gamma\bo\E^{\rev}\bo\PP,\qquad
   \C=\R\bo\PP'\bo Z(\vct_{C_8^m}).
\]
The proof of Proposition~\ref{prop:all} applies to $\C$ unchanged.
Indeed all pointed factors and their reverses have twists equal
to signs on doubles. Thus every simple corner of
$\operatorname{Mod}(\C)$ admits a spherical structure.

\smallskip
\noindent\emph{The distinguished module.} In $\R$ lift the
algebra of the isotropic line $x\bo s$ of order four over the
algebra $D$ of Lemma~\ref{lem:lift}, with the unit in $\PP$
understood. Denote the lift by $A_0$. It is Lagrangian since the
intermediate local category has dimension $4\cdot4$ and the cyclic
algebra has dimension four. Change the product ribbon pivot by the sign character
on $\PP$, so $d(s)=-1$. This pivot is
matched to $\D_{A_0}$ by \eqref{eq:internal}, since the two
signs cancel on each of the four summands before lifting and $d(D)\ne0$.

We claim that $\End_\R(\D_{A_0})$ has a unique pivot.
Write $\F=\D_{A_0}$ with its tensor product over $A_0$.
By \cite[Corollary~4.1(i)]{DMNO}, $\R\simeq Z(\F)$ with
forgetful functor given by free modules. Evaluating a module
endofunctor on $A_0$ identifies the endofunctor category with
$A_0$-bimodules up to tensor reversal. The latter category is
tensor equivalent to $\F\bo\F^{\mop}$ by
\cite[Corollary~4.1(ii)]{DMNO}.

A tensor automorphism of $\id_\F$ gives a half-braiding on the
unit of $\F$. Distinct automorphisms give nonisomorphic central
objects since every automorphism of the unit is scalar.
By adjunction each gives an invertible constituent of $A_0$ in
$\R$. All invertibles in $\R$ are powers of $s$, and free module
adjunction over $D$ gives, for $0\le k<4$,
\[
       \dim\Hom_\R(s^k,A_0)
       =\dim\Hom_{(\E^\gamma\bo\E^{\rev})_D^0}(\one,x^k)
       =\begin{cases}1&k=0,\\0&k\ne0.\end{cases}
\]
Thus $\Aut_\otimes(\id_\F)=1$ and
the same holds for $\F\bo\F^{\mop}$. This gives uniqueness, and
existence follows from the matched pivot. Extend $A_0$ by units
to $\C$ and put $\M_0=\C_{A_0}$.

\smallskip
\noindent\emph{The two families.} Write $e_1,\ldots,e_m$ for the coordinate generators of the
$C_8^m$ factor of the lines of $Z(\vct_{C_8^m})$, with trivial
character. Use multiplicative notation. Consider the two lists
\[
\begin{array}{ccccc}
 \M_0,& \M_{e_1},&\ldots,&\M_{e_m},&\M_z,\\
 \M_0,& \M_{e_1},&\ldots,&\M_{e_m},&\M_{z'},
\end{array}
\qquad z=s\prod_i e_i,\qquad z'=s'\prod_i e_i .
\]
Here $\M_v$ for a line $v$ means modules over the cyclic group
algebra on $v$. Each of these lines has order eight and
$q(v)^8=1$. Its braided cyclic category has a model with trivial
associator and braiding $q(v)^{ij}$ on powers $i,j$, by
\cite[Proposition~2.41]{DGNO}. Hence the group algebra exists,
and it is unique up to isomorphism since
$H^2(C_8,\CC^\times)=0$. We require no braided commutativity here.
The stabilizer of a simple class under the pointed factors is
$\langle v\rangle$ for $\M_v$, since the action on the pointed
coordinates is by translation on cosets. For $\M_0$ the stabilizer projects
trivially to the last pointed factor because this factor acts on its regular module. These tests
distinguish all labels within each list.

The product pivot changed by the sign on $s$ alone is spherical
and matched to the second list. Indeed it works for $\M_0$ by
construction, and all lines in the remaining cyclic groups
have dimension one, so \eqref{eq:internal} applies. This gives $H'(V)=0$ by
adjoining the regular module and applying Theorem~\ref{prop:bridge}.

\smallskip
\noindent\emph{The obstruction.} For the first list, write $X_i$ for the central lift of $e_i$ using
the braiding. Lift $s$ by the braiding and multiply its half-braiding
by the character of the last pointed factor taking $e_1$ to
$q(s)^{-1}$ and all other coordinate generators to one, including
the dual coordinates. Call the resulting central object $S$.
Each $X_i$ has self-braiding one. For $S\prod_i X_i$ the
self-braiding is $q(s)q(s)^{-1}=1$, since the $e_i$ have
trivial mutual crossings.
Their underlying lines are $e_i$ and $z$, respectively. Each acts
by the identity module functor on its own cyclic module. Indeed
the hexagon makes the half-braiding on the powers of that line
trivial in the cyclic group bases, so the action maps in Lemma~\ref{lem:action}
give the trivialization. This calculation works for a cyclic
group of any order.

Under a hypothetical pivot on the first list the dimension
$\delta$ of the action of a central invertible is independent
of the object by \eqref{eq:inter} and the trace argument of
Lemma~\ref{lem:action}. This argument uses only the half-braiding
and a nonzero connecting functor. Such functors are obtained from
free bimodules. Since central
actions multiply under composition, we obtain
\[
             \delta(X_i)=1,\qquad \delta(S\textstyle\prod_i X_i)=1,
             \qquad \delta(S)=1 .
\]
At $\M_0$, however, the extra character in $S$ acts on a regular
factor and is invisible up to module isomorphism. Indeed a module
endofunctor of the regular module is determined by its value on
the unit. Thus the action lies up to isomorphism in the fully
faithful copy of $\End_\R(\D_{A_0})$ obtained by taking identities
on the other factors. Its dimension there must be $-1$. To compute
it, use the pivot on the pair consisting of the regular module and
$\M_0$ given by the matched choice $d(s)=-1$. On the regular
module the central action is right tensoring by $s$, whose two
dimensions are both $-1$. Transport across the pair gives $-1$,
and uniqueness on the indicated subcategory makes this value
independent of the pivot on the list. This contradiction
proves $H(V)=\infty$.

\smallskip
\noindent\emph{Proper subfamilies.} If $\M_0$ is omitted, interchange $\PP$ and $\PP'$.
If the last label is omitted, use the identity. If $\M_{e_j}$ is
omitted, use the tensor autoequivalence sending
$e_j\mapsto s^{-1}s'e_j$ and fixing all complementary factors.
This is \eqref{eq:shear} with the $j$th cyclic coordinate in place
of $W$. Indeed $s^{-1}s'$ has order four and self-braiding $t^{-4}$,
so its cyclic category has trivializable associator by the same
pointed classification. Its powers therefore give a monoidal map
from the cyclic group of order eight to the central lines of the
complement via the braiding. This supplies exactly the multiplication
and half-braiding used in \eqref{eq:shear}. The autoequivalence
fixes $A_0$ and the other selected coordinate algebras and takes
the algebra on $z$ to that on $z'$ by uniqueness. Transport of
module categories gives the asserted biequivalences.

These autoequivalences also preserve the regular module up to
equivalence. Adjoining it to both lists and applying
Theorem~\ref{prop:bridge} shows that the first list has
$h(S)=0$ on every proper subset. On the full list,
$h(V)\ge H(V)=\infty$.
\end{proof}

\section{Further questions}\label{sec:questions}

\subsection{Conceptual consequences}
Over the rank-$192$ category in Theorem~\ref{thm:negative}, the
regular module has matching height zero and the module constructed
there has matching height $\infty$. In both cases the dual is tensor
equivalent to the base. Matching thus depends on the Morita context
even when the tensor equivalence classes at its two ends are fixed.

Theorems~\ref{thm:match} and~\ref{thm:bicat} identify how much
information a family of contexts can carry. With a variable base,
any normalized monotone height function is possible. For a fixed
base, Theorem~\ref{prop:helly} bounds the size of a minimal obstruction.
No finite bound on the size of the subfamilies to be tested works
uniformly for all bases. Theorem~\ref{thm:bicat}(ii) rules out even a test that uses the
separate biequivalence types of all proper full sub-bicategories.

Theorems~\ref{thm:F} and~\ref{thm:large} show that enlarging the
list of individual tests to an entire Morita class still leaves a
compatibility problem. Every category in the class can be
sphericalizable even when \emph{no} pivot at the regular object
extends to all the other objects simultaneously.

\smallskip
\noindent\textbf{The pseudo-unitary case.}
If $\C$ is pseudo-unitary, all matching heights vanish. Indeed its
canonical spherical pivot is flexible \cite[Proposition~5.8]{Sch}.
This also follows from \eqref{eq:internal}. For every simple $m$
the object $[m,m]$ contains $\one$, so its dimension for the
positive pivot is strictly positive. This applies in particular
to unitary fusion categories.

\subsection{A fixed base}
For a fixed fusion category $\C$, which cosets in
Lemma~\ref{lem:coset} occur for modules $\M$ satisfying
$\C^*_\M\simeq_\otimes\C$? Theorem~\ref{thm:negative} realizes
the empty matching set with this restriction. What is the smallest
rank of a sphericalizable base in such an example? Can the base
be modular? Theorem~\ref{thm:F} concerns simultaneous matching, and in
Chen's example \cite[Corollary~3.1]{Chen} the nonpivotal dual
precludes the required equivalence.

\subsection{Restrictions on the base}
Which normalized monotone functions occur for selected modules if
the base in Theorem~\ref{thm:match} is required to be modular?
What if every Morita dual must be sphericalizable?
The examples in Theorem~\ref{thm:large} give arbitrarily large
minimal obstructions under both restrictions. Theorem~\ref{thm:twists} reduces the first
question to realizing prescribed heights by the degrees and twists
of Lagrangian algebras in one center.

\subsection{The whole completion}
By Theorem~\ref{prop:bridge} the relative pivotal height on all
simple objects of a connected fusion $2$-category is the matching
height for all indecomposable modules over the endomorphism
category of the tensor unit, up to tensor reversal. The example
in Theorem~\ref{thm:F} has infinite global height. Can the global
height be finite and positive? Equivalently, can the least slope
order among flexible pivots on a braided fusion category be
greater than one when a flexible pivot exists? A nonspherical
flexible pivot alone does not determine the minimum
\cite[discussion following Definition~3.15]{Sch}.

\subsection{Compatibility on overlaps}
In Theorems~\ref{thm:bicat}(ii) and~\ref{thm:large}, the local
biequivalences are chosen separately. One can ask what must be
recorded on intersections to recover the obstruction. For instance,
if we choose matched pivots on subfamilies, their ratios on an
overlap lie in the intersection of the corresponding subgroups
$B_\M$. Can these ratios and the choices of module traces be
organized into a descent criterion that is independent of the
regular object? It would be useful to know whether a cohomological
obstruction constructed in this way detects the relative pivotal
height at each threshold.

\appendix
\section{Symplectic WZW data and local module calculations}\label{app:sympl}

We give the computations used in Section~\ref{sec:sympl}.
In $\mathcal S=\mathcal C(\mathfrak{sp}_6,4)$ the simple objects
are indexed by partitions $\lambda=(a,b,c)$ with
$4\ge a\ge b\ge c\ge0$. We abbreviate $\lambda$ to $abc$.
The nontrivial invertible $J=444$ acts by rotated complement
\[
           J(abc)=(4-c,4-b,4-a).
\]
Write $T=\one\oplus J$ and $\E=\mathcal S_T^0$ as in
Section~\ref{sec:global}.

\subsection{Locality and splitting}
The twist of $abc$ is $\exp(2\pi\sqrt{-1}\,h_{abc})$, where
\[
              h_{abc}=\frac{a(a+6)+b(b+4)+c(c+2)}{32}
\]
by \cite[(2)]{LZ}. In particular $h_{444}=3$.
Substitution gives $h_{J\lambda}-h_\lambda=3-(a+b+c)/2$.
Balancing therefore makes the double braiding with $J$ equal
to $(-1)^{a+b+c}$. An induced module is local precisely for an
even partition, meaning that $a+b+c$ is even. Conversely the
$J$-action on any local module identifies its underlying object
with its translate, so locality forces each constituent to be even.
Every simple local module is a summand of an induction from one
of its constituents by free module adjunction.

For simple objects $X,Y$ of $\mathcal S$, this adjunction gives
\[
    \Hom_{\mathcal S_T}(XT,YT)
       \simeq\Hom_{\mathcal S}(X,Y)\oplus\Hom_{\mathcal S}(X,YJ).
\]
The two labels in a free orbit thus induce the same simple
module, while distinct orbits have disjoint supports. A fixed point
satisfies $a+c=4$ and $b=2$, giving $222,321,420$. Each has a
two-dimensional endomorphism algebra after induction and hence
splits into two distinct simples. The underlying induced module
is two copies of the fixed point, so each summand forgets to one
copy. The eight free orbits and three fixed points give
$\rk(\E)=8+2\cdot3=14$.

\subsection{Dimensions and twists}
For $\lambda=(a,b,c)$ and $\rho=(3,2,1)$ the symplectic
Kac--Peterson formula \cite[(5.20)]{FS} gives
\[
   \FP_{\mathcal S}(\lambda)=
   \frac{\det\bigl(\sin(\pi(\lambda_i+\rho_i)\rho_j/8)\bigr)_{i,j=1}^3}
        {\det\bigl(\sin(\pi\rho_i\rho_j/8)\bigr)_{i,j=1}^3}.
\]
Put $u=t+t^{-1}=2\cos(\pi/8)$. Divide each entry by $\sin(\pi/8)$, use $p_0=0$, $p_1=1$,
$p_{k+1}=up_k-p_{k-1}$ for the resulting sine ratios, and reduce
modulo $u^4-4u^2+2$. The module dimension is the dimension of
the underlying object divided by $2$ \cite[Lemma~3.5, proof]{DNO}.

Thus a free orbit contributes its representative's dimension,
and each simple from a fixed point contributes half that dimension.
For example the numerator matrix of sine ratios for $321$ has
entries $p_{18},p_{12},p_6$ in the first row, $p_{12},p_8,p_4$
in the second, and $p_6,p_4,p_2$ in the third. The determinant
quotient divided by two gives $2u^3+4u^2-2u-4$. The twist exponent
on each constituent is $16h_{abc}\bmod16$, since the twist is
inherited under local induction. For $321$ this gives $21\equiv5$.

The following table records one representative of each local orbit. An asterisk
means that the fixed point splits into two simples, each of the
listed dimension and twist. Write the twist as $t^e$.
\begin{center}
\begin{tabular}{@{}lrl@{}}
\toprule
Label & $e$ & Frobenius--Perron dimension in $\E$\\
\midrule
$000$ & $0$ & $1$\\
$110$ & $6$ & $u^2+2u$\\
$200$ & $8$ & $u^2+2u+1$\\
$211$ & $12$ & $2u^3+3u^2-2u-2$\\
$220$ & $14$ & $2u^3+3u^2-2u-2$\\
$222^*$ & $2$ & $u^3+u^2-2u-1$\\
$310$ & $0$ & $2u^3+4u^2-1$\\
$321^*$ & $5$ & $2u^3+4u^2-2u-4$\\
$330$ & $8$ & $2u^3+3u^2-2u-1$\\
$400$ & $4$ & $u^2+2u$\\
$420^*$ & $10$ & $u^3+2u^2-1$\\
\bottomrule
\end{tabular}
\end{center}

These entries give three identities used in the proof of
Lemma~\ref{lem:Elocal}. The only nonunit simple of trivial twist
is $Y=310$. Its dimension $d=2u^3+4u^2-1$ is greater than $2$.
Adding the squares of all entries with a factor two on the starred
rows and reducing modulo $u^4-4u^2+2$ gives
\[
       \FP(\E)=4(1+d)^2
          =32\bigl(8u^3+15u^2-4u-8\bigr).
\]

\section*{Acknowledgements}
The author used ChatGPT to help develop and check the proofs, search
the literature and prepare the manuscript.

\end{document}